\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.19in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,graphicx}
\usepackage[final]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,64,90}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={David Ganz},pdftitle={Integral differential operators and the Tate factor of multiple zeta values}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\allowdisplaybreaks[2]
\title{\vspace{-2.7em}\bfseries\color{ink}Integral differential operators and the Tate factor of multiple zeta values}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
Consider the integral polynomial lattice with basis $t^n/H_n$ tensored with an ordinary divided power algebra, where $H_n$ is the denominator sequence in the proposed integral presentation of multiple zeta values. We determine the possible matrix entries of finite-order differential operators by primewise residue counts. All operators preserve the filtration by the Tate exponent. We classify stable ideals, give a finite generation criterion and compute a quotient of the first Tate ideal in which each prime permits exactly three digits. The logarithm of the resulting index through exponent $N$ is asymptotic to $3N$. We describe the algebra of reduced operators modulo every prime power by functions on $p$-adic integers, compute primitive ideals and classify finite projectives under precise finiteness hypotheses. We also recover the distinguished variables from the abstract ring and determine the Hasse--Schmidt integrability of its derivations. Our algebraic results hold for a larger class of generalized divided power algebras. For the Tate sequence we characterize endomorphisms and relate the possible images of the distinguished variable to equality of log canonical and $F$-pure thresholds after reduction. The application to numerical multiple zeta values assumes the integral presentation.
\end{abstract}

\section{A question about denominators}

Let $t$ be an indeterminate, and consider a lattice with basis $u_n=t^n/H_n$ inside $\mathbb Q[t]$, where $H_n$ are positive integers. The operator $\partial_t$ acts by
\[
  \partial_t u_n=\frac{nH_{n-1}}{H_n}\,u_{n-1}.
\]
Here $n\ge1$. For $H_n=n!$ the coefficient is always one. In the example motivating this paper, the coefficient has a denominator divisible by $p$ at $n=(p-1)/2$ for every prime $p\ge5$. Could operators of higher order compensate for this loss?

We study this question for the sequence
\begin{equation}\label{eq:actual}
 H_n=24^{-n}\prod_p p^{q_p(2n)+v_p(q_p(2n)!)},
 \qquad q_p(b)=\left\lfloor\frac{b}{p-1}\right\rfloor .
\end{equation}
Here and below $v_p(p)=1$. For a set $J$ of indices write $\Gamma$ for the subring of $\mathbb Q[z_j:j\in J]$ with integral basis
\[
 z^{[\alpha]}=\prod_{j\in J}z_j^{\alpha_j}/\alpha_j!,
\]
where $\alpha$ ranges over nonnegative, finitely supported multi-indices. Consider the ring
\[
 A=\bigoplus_{n\ge0}u_n\Gamma .
\]
By an integral differential operator we mean a $\mathbb Z$-linear map of finite order in the commutator definition \cite{Stacks}. Thus $P$ has order at most $d$ when every iterated commutator with $d+1$ multiplication operators vanishes. Write $D(A)$ for this ring, and call a $D(A)$-submodule of $A$ a stable ideal.

\begin{theorem}\label{th:opening}
For the sequence \eqref{eq:actual}, fix source and target basis vectors $u_nz^{[\alpha]}$ and $u_mz^{[\beta]}$.
\begin{enumerate}
\item Every integral differential operator has zero entry between them if $m<n$.
\item Suppose $m\ge n$. For $p\ge5$ put $h=(p-1)/2$ and set
\[
 F_{p,s}(n)=\#\{j\ge0:\lfloor n/p^j\rfloor\bmod h\ \ge s\}
 \qquad (1\le s<h).
\]
The possible entries form $C(n,m)\mathbb Z$, where $C(n,m)>0$ is prime to $6$ and
\[
 v_p(C(n,m))=\max\bigl(\{0\}\cup
       \{F_{p,s}(n)-F_{p,s}(m):1\le s<h\}\bigr).
\]
Any allowed images on finitely many distinct basis vectors can be prescribed simultaneously, subject only to these entry conditions.
\item Every finitely generated $D(A)$-submodule of $A$ is cyclic. The ideal $A\cap tB$ for $B=\mathbb Q[t,z_j:j\in J]$ is stable and requires infinitely many $D(A)$-generators. The ring $A$, with no grading or specified elements, determines the pair $\{t,-t\}$.
\end{enumerate}
\end{theorem}

For example, at $p=5$ the count $F_{5,1}(n)$ records the odd terms in the sequence $n,\lfloor n/5\rfloor,\ldots$. The shift from $1$ to $2$ incurs a factor of $5$. The shift from $1$ to $3$ incurs no such factor, even though it crosses the same step. To realize a loss of exactly $a\ge1$ at this prime, choose
\[
 n=5^{a-1},\qquad m=2\cdot5^{a-1}.
\]
Then all $a$ positive quotients for $n$ are odd and all those for $m$ are even. Thus the obstruction to a matrix entry can have arbitrarily high valuation.

Our method uses the decomposition into shifts and polynomials in Euler operators familiar from the study of semigroup algebras over fields, as in Saito and Traves \cite[Theorem 2.1]{ST}. In the present setting all nonnegative exponents occur. The restriction on a shift comes from the arithmetic of the coefficients. Its exact size is found by varying an exponent in a fixed $p$-adic neighbourhood while imposing unrelated residues modulo an integer prime to $p$. This last step also explains why some restrictions disappear when one first localizes the ring.

\subsection{Scope and relation to previous work}

The motivating arithmetic question concerns the integral span of multiple zeta values, where a rational change of basis can alter all the integral differential operators. Brown's theorem on mixed Tate motives yields Hoffman spanning over $\mathbb Q$ \cite{Brown}. Hirose, Maesaka, Seki and Watanabe give an integral spanning set using indices with entries at least two \cite{HMSW}. Hirose gives a reduction to Hoffman words by confluence relations over the localization at two \cite[Theorem 4]{Hirose}. These statements concern different coefficient rings and different generating sets. We state the precise basis hypothesis for our numerical application at the end. All preceding theorems use an indeterminate $t$ and an explicitly specified integral lattice. In particular none of the calculations of operators requires a conclusion about numerical period relations.

There is an existing framework for the underlying commutative rings. Nagpal and Snowden \cite[Sections 2--4]{NS} developed the module theory of generalized divided power algebras from sequences of factors controlling multiplication. We identify the sequence for each of our distinguished variables in Section~\ref{sec:class}. Their description over fields explains the form of the reduced commutative algebras. Our problem depends on which operators on those reductions are restrictions of global integral operators. In the infinite-variable setting, Ganapathy \cite{Ganapathy} studies equivariant modules for the positive-characteristic divided power algebra. Here the submodules of interest are stable under the integral operators, and no equivariance under a linear group is required.

The liftability of operators in positive characteristic can depend subtly on the integral model. Jeffries and Singh \cite[Theorem 1.2]{JS} exhibit nonlifting for classical invariant rings by studying the Frobenius trace. In our setting the reduced algebras have nilpotents, and the failure to lift already has a direct explanation in terms of the exponents that can decrease. An independent issue is the distinction between taking differential operators after localizing and localizing the given operator ring. Proposition~\ref{prop:local} exhibits that distinction at every prime.

Our use of functions on $p$-adic integers has precedents in the higher Euler operators in Bernstein--Sato theory. Bitoun \cite[Lemma 1.1.6]{Bitoun} identifies an algebra of higher Euler operators with binomial coefficient functions. Bitoun and Quinlan-Gallego \cite[Section 2]{BQ} use locally constant functions to describe degree-zero operators on a polynomial ring over a coefficient ring of prime power characteristic. The degree-zero part of Theorem~\ref{th:modular} has this form, with functions evaluated directly on exponents. The positive shifts bring in additional restrictions. A single function must control several residue classes, some values are forced to vanish, and products acquire a factor that records the failure of the associated minimum valuations to add. We derive these restrictions in the integral basis and give their exact composition law.

\subsection{Two types of information}

An entry takes values in an ideal of $\mathbb Z$. Theorems~\ref{th:entries} and \ref{th:stable} show how these ideals govern stability and finite generation, and Theorem~\ref{th:index} measures their cumulative effect. One can interpolate a finite list of columns but the orders used for successive lists need not remain bounded. Accordingly we treat the pointwise closure separately in Theorem~\ref{th:radical}.

Keeping a finite order bound retains polynomial dependence on the distinguished exponents. This leads to a second set of results. Theorem~\ref{th:symbols} gives normal forms, Proposition~\ref{prop:test} gives finite arithmetic tests, and Theorem~\ref{th:modular} gives the reduced operators, with a completion in Corollary~\ref{cor:completion}. The common period bound of Lemma~\ref{lem:period} controls products, giving a locally nilpotent radical and a classification of primitive ideals for the bounded-shift ring in Theorem~\ref{th:primitive}. Theorem~\ref{th:projective} describes projectives when the number of ordinary variables is finite. Proposition~\ref{prop:infinite} explains a limit on extending these results without a shift bound. We close the algebraic analysis by treating first-order operators and the lengths to which they integrate in Theorems~\ref{th:der} and \ref{th:hs}.

We also ask how the Tate variable can move under an endomorphism. A nonzero linear coefficient forces its image to vanish along the entire rational hyperplane $t=0$. With zero linear coefficient the image can even be independent of $t$. Sections~\ref{sec:subimages} and~\ref{sec:threshold} determine the arithmetic tests in these two cases. The second test can encode equality of thresholds on arithmetic progressions of primes.

\section{The class of rings}\label{sec:class}

Fix a nonnegative integer $r$ and, for each $1\le i\le r$, choose integers $h_{i,p}$ indexed by the primes satisfying
\begin{equation}\label{eq:conditions}
 2\le h_{i,p}\le p,\qquad
 h_{i,p}\longrightarrow\infty\quad(p\longrightarrow\infty),
 \qquad h_{i,p}<p\ \text{for infinitely many }p.
\end{equation}
For $2\le h\le p$ set
\[
 d_{p,h}(n)=\lfloor n/h\rfloor+v_p(\lfloor n/h\rfloor!),
 \qquad H_i(n)=\prod_p p^{d_{p,h_{i,p}}(n)} .
\]
These products are finite. The functions $d_{p,h}$ are nondecreasing and superadditive by the floor inequality and integrality of binomial coefficients. Legendre's formula gives $d_{p,p}(n)=v_p(n!)$. In \eqref{eq:actual} the prime $2$ contributes valuation
$2n+v_2((2n)!)-3n=v_2(n!)$, and $3$ contributes $n+v_3(n!)-n=v_3(n!)$. Thus \eqref{eq:actual} is the case $r=1$ with $h_{1,p}=p$ at $2,3$ and $h_{1,p}=(p-1)/2$ elsewhere.

With $\mathbb N=\{0,1,\ldots\}$ and $n\in\mathbb N^r$, write
\[
 H(n)=\prod_i H_i(n_i),\qquad u_n=\frac{t^n}{H(n)},\qquad
 A=\bigoplus_{n\in\mathbb N^r}u_n\Gamma
 \ \subset\ B=\mathbb Q[t_1,\ldots,t_r,z_j:j\in J].
\]
Superadditivity makes $A$ a ring. Its rationalization is $B$. Each $t_i$ equals $u_{\epsilon_i}$ for the corresponding standard basis vector $\epsilon_i$. We call the $t_i$ distinguished variables. No restriction on the cardinality of $J$ is needed.

For $h<p$, use least nonnegative residues and define
\begin{align*}
 S_{p,h,s}(n)&=\sum_{\substack{1\le b\le n\\ b\equiv s\bmod h}}(1+v_p(b)),
   &&0\le s<h,\\
 F_{p,h,s}(n)&=S_{p,h,s}(n)-S_{p,h,0}(n).
\end{align*}
Since $h$ is prime to $p$, we have $S_{p,h,0}(n)=d_{p,h}(n)$. For $1\le s<h$,
\begin{equation}\label{eq:residue}
 F_{p,h,s}(n)=
 \#\{j\ge0:\lfloor n/p^j\rfloor\bmod h
                    \ \ge (s p^{-j}\bmod h)\}.
\end{equation}
Indeed $1+v_p(b)$ counts the $j\ge0$ for which $p^j\mid b$. Dividing these terms by $p^j$ gives the class $s p^{-j}$ modulo $h$. In each initial interval the class $0$ occurs the same number of times as every nonzero class except those occurring once more in the last incomplete block. This proves \eqref{eq:residue}. In particular $F$ is nonnegative and $F_{p,h,0}=0$. The inverse power in \eqref{eq:residue} disappears for $p\equiv1\bmod h$.

For $n\le m$ coordinatewise define
\begin{align}
 c_{p,h}(x,y)
 &=\begin{cases}
 \displaystyle\max_{0\le s<h}\big(F_{p,h,s}(x)-F_{p,h,s}(y)\big),&h<p,\\
 0,&h=p,
 \end{cases}\label{eq:c}\\
 C(n,m)&=\prod_p p^{\sum_{i=1}^r c_{p,h_{i,p}}(n_i,m_i)}.\label{eq:C}
\end{align}
The exponent vanishes if every $h_{i,p}>m_i$, since in that case each nonzero-class count is $1$ or $0$ according as the argument is at least $s$ or less than $s$. This gives a finite positive integer, and $C(n,n)=1$.

\subsection{The generalized divided power description}

For one distinguished index omit $i$ and set
\[
       \pi_d=\prod_{p: \ d=h_p p^j\text{ for some }j\ge0}p
                  \qquad(d\ge2).
\]
This finite product can be empty. If $(\pi_d,\pi_e)$ is a proper ideal of $\mathbb Z$, a common prime divisor places $d,e$ in the same chain $h_p,h_pp,h_pp^2,\ldots$. Thus $d\mid e$ or $e\mid d$, precisely admissibility in \cite[Section 2.5]{NS}. Legendre's formula gives
\[
         H(n)=\prod_{d\ge2}\pi_d^{\lfloor n/d\rfloor}.
\]
Indeed the exponent of $p$ on the right is $\sum_{j\ge0}\lfloor n/(h_p p^j)\rfloor=d_{p,h_p}(n)$. The structure constant in $u_nu_m$ is consequently
\[
  \prod_{d\ge2}\pi_d^{\lfloor(n+m)/d\rfloor
                            -\lfloor n/d\rfloor-\lfloor m/d\rfloor}.
\]
This proves the identification with the generalized divided power algebra of \cite[Definition 3.2]{NS}. When reduced at $p$ it has a first digit of length $h_p$ followed by digits of length $p$, in the terminology of divisible bases \cite[Proposition 3.8]{NS}. We will use a local basis proving this description directly. The numbers $F_{p,h,s}$ compare the costs of different residue classes on a fixed interval. The minimum over classes comes from every exponent in a $p$-adic neighbourhood having to pass a common integrality test.

\section{The matrix entries of integral operators}

\begin{theorem}\label{th:entries}
On the basis $u_nz^{[\alpha]}$ of $A$, the ideal of possible entries of $D(A)$ from $(n,\alpha)$ to $(m,\beta)$ is zero unless $n\le m$. When $n\le m$ it is $C(n,m)\mathbb Z$. Every specification of finitely many columns with finite support meeting these conditions is realized by one operator.
\end{theorem}

\begin{proof}
We separate the proof into four steps.

\medskip\noindent\textbf{Polynomial dependence on the source.}
Fix $\alpha,\beta$. Apply an operator to $f(t)z^{[\alpha]}$ and take the coefficient of $z^{[\beta]}$ in the divided power basis. After extending scalars to $\mathbb Q$, this gives a differential operator on $\mathbb Q[t_1,\ldots,t_r]$ of at most the original order, since the two coefficient maps commute with $t_i$-multiplication. Write this operator as $P$. For $a\in\mathbb Z^r$, let $b_a(n)$ be the coefficient of $t^{n+a}$ in $P(t^n)$, taken as zero at a negative exponent. This is a rational polynomial in $n$. In fact, for an operator of order at most $d$, commuting the factors $t_i$ past $P$ gives
\[
 P(t^n)=\sum_{\substack{\ell\le n\\|\ell|\le d}}
  \binom n\ell t^{n-\ell}P_\ell(1),
 \qquad P_\ell=\prod_i [\,\cdot\,,t_i]^{\ell_i}(P)
\]
with the commutators composed as maps on operators. Extracting the coefficient expresses $b_a(n)$ as a sum of binomial polynomials times the coefficients $[t^{a+\ell}]P_\ell(1)$. Only finitely many shifts occur for these fixed $\alpha,\beta$. The normalized entry at any $n$ with $n+a\ge0$ is
\begin{equation}\label{eq:entry}
 b_a(n)\frac{H(n+a)}{H(n)}\in\mathbb Z .
\end{equation}

\medskip\noindent\textbf{Exclusion of negative shifts.}
Suppose $a_i=-b<0$. Fix the other coordinates of $n$ arbitrarily large so that their targets are nonnegative. For infinitely many primes we have $b<h=h_{i,p}<p$. Discard the finitely many primes in the other fixed denominator ratios or in the denominators of the polynomial coefficients. For $n_i=kh$, $1\le k\le d+1$, the $i$th valuation in the ratio in \eqref{eq:entry} is $-1-v_p(k)$. Thus the univariate specialization of $b_a$ vanishes modulo $p$ at the $d+1$ distinct residues $kh$ for every remaining $p>d+1$. It has degree at most $d$. All its coefficients vanish modulo infinitely many primes, hence vanish over $\mathbb Q$. Varying the fixed coordinates on this infinite rectangular grid gives $b_a=0$.

\medskip\noindent\textbf{The least possible loss at one prime.}
Take $a\ge0$, fix $n$ and $p$, and put
\[
 D_p(k)=v_p\left(\frac{H(k+a)}{H(k)}\right)\qquad(k\in\mathbb N^r).
\]
For one coordinate abbreviate $x=n_i$, $y=x+a_i$, $h=h_{i,p}$. If $h=p$, the increment at $k_i$ is $\sum_{b=1}^{a_i}v_p(k_i+b)$, constant on a sufficiently small $p$-adic neighbourhood of $x$. Denote the value there by $L_i$.

If $h<p$, the increment is
\[
 \sum_{\substack{1\le b\le a_i\\ h\mid k_i+b}}(1+v_p(k_i+b)).
\]
For $k_i\equiv x\bmod p^N$ with $N$ large, all the valuations in this finite range equal $v_p(x+b)$. We can choose $k_i\bmod h$ freely in this neighbourhood by the Chinese remainder theorem. Consequently the minimum is
\[
 L_i=\min_{0\le s<h}\big(S_{p,h,s}(y)-S_{p,h,s}(x)\big),
\]
since $x+b$ ranges in the class $s=x-k_i\bmod h$ for the selected terms. In both cases the increment at $x$ minus $L_i$ is exactly $c_{p,h}(x,y)$.

Put $L=\sum_i L_i$. For every sufficiently large $N$, $D_p(k)\ge L$ on $k\equiv n\bmod p^N$, and this bound is attained in that class by independent choices of the coordinates. If $b_a(n)\ne0$, for sufficiently large $N$ the value $v_p(b_a(k))$ there equals $v_p(b_a(n))$, by clearing a common denominator of the polynomial. Applying \eqref{eq:entry} at a minimizing $k$ proves $v_p(b_a(n))\ge-L$. This gives the asserted divisibility at $n$.

\medskip\noindent\textbf{Realization and isolation.}
Write $E_i=t_i\partial_{t_i}$. We construct a polynomial $b$ such that $t^a b(E)$ preserves $A$ and realizes the exact valuation $D_p(n)-L$ at the chosen source. For $L=0$ take $b=1$. Otherwise fix the neighbourhood above. There is an integer-valued rational polynomial $Q$ on $\mathbb N^r$ equal to $1$ at $n$ and vanishing modulo $p$ off that neighbourhood. Indeed take
\[
 Q(k)=\prod_{i=1}^r\prod_{j=0}^{N-1}
 \left(1-\left(\binom{k_i}{p^j}-\binom{n_i}{p^j}\right)^{p-1}\right).
\]
Modulo $p$, $\binom{x}{p^j}$ is digit $j$ of $x$ in base $p$, by expanding $(1+X)^x$ as a product of the digit powers of $1+X^{p^j}$. Now $b=Q^L/p^L$ works. On the neighbourhood the denominator is absorbed by the ratio in \eqref{eq:entry}, and elsewhere $Q^L$ absorbs it. At all other primes the values of $b$ are integral. A rational differential operator preserving $A$ restricts to an integral operator by the commutator definition.

The entry at $n$ from the shift $t^a$ itself is $H(n+a)/H(n)$. Taking integer combinations with the preceding operators for the finitely many primes dividing this ratio realizes exactly its required divisor $C(n,n+a)$ by B\'ezout's identity. All these operators have the same shift. To handle $z^{[\alpha]}$, first apply $\prod_j\partial_{z_j}^{\alpha_j}$, which lowers each divided power without a scalar, and at the end multiply by $z^{[\beta]}$.

Finally, on any finite list of basis vectors we can select one input and kill the rest. In each relevant variable use polynomials in its Euler operator formed from $\binom E\ell$ with integral coefficients. On the exponents $0,\ldots,M$ the evaluation matrix of these polynomials for $\ell=0,\ldots,M$ is triangular with diagonal one. Thus exact integral interpolation is possible. Products of the selectors over the finitely many coordinates in the list separate its vectors. Composing before the shift and adding the resulting operators proves the assertion about columns.
\end{proof}

\section{Symbols of fixed order and finite tests}\label{sec:symbols}

The entry formula allows the order to grow when additional columns are prescribed. A different question is whether a specified rational operator of bounded order preserves $A$. We give a finite test for each of its coefficients. The same test is useful for comparing the global and local operator rings.

Let $T=\bigoplus_n\mathbb Z u_n$, so $A=T\otimes_{\mathbb Z}\Gamma$. Write $E=(E_1,\ldots,E_r)$ for the Euler operators of the distinguished variables. For $a\in\mathbb N^r$ define
\[
 U_a=\left\{b\in\mathbb Q[X_1,\ldots,X_r]:
        b(n)\frac{H(n+a)}{H(n)}\in\mathbb Z
                    \text{ for all }n\in\mathbb N^r\right\}.
\]
An empty product has value one. The integer-valued polynomials $U_0$ act diagonally, while $U_a$ measures the extra denominators allowed at shift $a$.

\begin{theorem}\label{th:symbols}
Every element of $D(T)$ is a unique finite sum of operators $t^a b_a(E)$ with $b_a\in U_a$. Composition is given by
\[
 \big(t^a b(E)\big)\big(t^c g(E)\big)
    =t^{a+c} b(E+c)g(E).
\]
More generally, an operator of order at most $d$ in $D(A)$ has the unique expression
\begin{equation}\label{eq:normal}
 \sum_{|\nu|\le d}\ \sum_{\beta,a}
 z^{[\beta]}t^a b_{a,\beta,\nu}(E)\partial_z^\nu,\qquad
 b_{a,\beta,\nu}\in U_a,\qquad
 \deg b_{a,\beta,\nu}\le d-|\nu|.
\end{equation}
For each $\nu$ only finitely many pairs $(a,\beta)$ occur. All families with these properties give operators of order at most $d$.
\end{theorem}

\begin{proof}
For the assertion on $T$, use polynomial dependence and the exclusion of negative shifts in the proof of Theorem~\ref{th:entries}. The action on $t^n$ determines every polynomial since $\mathbb N^r$ is Zariski dense. The composition identity follows on these monomials.

For the second assertion write $P_\nu$ for the operator obtained from $P$ by taking $\nu_j$ commutators with multiplication by $z_j$ for each $j$. The commutator maps commute. In the rational polynomial ring, moving the factors of $z^\alpha$ through $P$ gives
\[
 P\big(f(t)z^{[\alpha]}\big)
  =\sum_{\nu\le\alpha,\ |\nu|\le d}
       z^{[\alpha-\nu]}\frac{P_\nu(f)}{\nu!}.
\]
Here $\nu!=\prod_j\nu_j!$. In particular the restriction of $P_\nu/\nu!$ to $T$ takes values in $A$. To see integrality, take $\alpha=\nu$, isolate the term with this index and induct on $|\nu|$. All other terms are integral by induction. This restriction has order at most $d-|\nu|$ in the $t$ variables. Taking its individual $z^{[\beta]}$ coefficients and applying the result for $T$ gives \eqref{eq:normal}. Only finitely many $\beta$ and shifts occur for each fixed $\nu$ by the commutator expansion in the $r$ variables $t_i$, which uses finitely many polynomial values. This argument also gives uniqueness. Conversely $\partial_z^\nu$ lowers the divided power indices without introducing any scalar. The indicated factors therefore preserve $A$ and have the stated combined order bound. For an infinite set $J$, on any given polynomial only finitely many $\nu$ act. To check an iterated commutator on a given input, take the union of the finite variable supports of the input and all multipliers. Terms involving differentiation outside this union contribute zero throughout.
\end{proof}

For a prime $p$ and a choice $h=h_{i,p}<p$, let the index $\rho_i$ range over $0,\ldots,h-1$ and put
\begin{equation}\label{eq:localw}
 W_{i,a_i,\rho_i}(X_i)=
   \prod_{\substack{1\le b\le a_i\\\rho_i+b\equiv0\bmod h}}
         \frac{p(X_i+b)}h .
\end{equation}
When $h_{i,p}=p$ use a single index $\rho_i=*$ and take
\[
 W_{i,a_i,*}(X_i)=\prod_{b=1}^{a_i}(X_i+b).
\]
Write $\mathcal R_p$ for the finite product of these index sets, $\rho_p(n)$ for the index obtained from $n$ by reduction or the symbol $*$, and $W_{p,a,\rho}$ for the product of the corresponding polynomials. The distinction at $h=p$ is essential. A class modulo $h$ is freely variable in a $p$-adic neighbourhood exactly in the first case.

\begin{proposition}\label{prop:test}
For a polynomial $b\in\mathbb Q[X_1,\ldots,X_r]$ the following are equivalent.
\begin{enumerate}
\item $b$ belongs to $U_a$.
\item At every prime $p$ and every $\rho\in\mathcal R_p$, the polynomial $W_{p,a,\rho}\,b$ takes $\mathbb Z_{(p)}$-values on $\mathbb N^r$.
\item For each prime dividing a coefficient denominator of $b$ and each corresponding $\rho$, the preceding test holds on the box
\[
       0\le n_i\le a_i+\deg_{X_i} b .
\]
\end{enumerate}
For $b=0$ the test is empty.
\end{proposition}

\begin{proof}
At $n$ the valuation of $H(n+a)/H(n)$ is the valuation of $W_{p,a,\rho_p(n)}(n)$ by the increment formula in the entry theorem. For each $\rho$ the set $\{n: \rho_p(n)=\rho\}$ is dense in $\mathbb Z_p^r$ by the Chinese remainder theorem. Since $\mathbb Z_p$ is closed in $\mathbb Q_p$, the test on this set extends by continuity to the whole space. This proves the equivalence of the first two conditions.

To test integer values locally, write a polynomial of separate degrees $d_i$ in the basis $\prod_i\binom{X_i}{j_i}$ with $j_i\le d_i$. Each coefficient is an integer linear combination of the evaluations on the corresponding box, by triangular interpolation with diagonal one. Thus the box suffices. The factors $W$ have $p$-integral coefficients, so every other prime passes automatically.
\end{proof}

\begin{corollary}\label{cor:lattice}
For prescribed $a,d$ the group of symbols $b\in U_a$ of total degree at most $d$ is a full lattice in the rational space of polynomials of that degree. Given the integers $H(n)$ needed on $0\le n_i\le d+a_i$ and the parameters $h_{i,p}$ at the resulting finitely many primes, an integral basis of this lattice can be found by linear equations and congruences.
\end{corollary}
\begin{proof}
All integral coefficient polynomials belong to the lattice. Interpolating first from $0\le n_i\le d$, the denominators of the values divide the least common multiple $M$ of $H(n+a)/H(n)$ on this box. Therefore $Mb$ has integral coefficients in the binomial basis. Start with arbitrary such coefficients respecting total degree. Only primes dividing $M$ need testing, since an integer-valued polynomial has integral values even at primes occurring in its binomial basis denominators. Proposition~\ref{prop:test} now imposes finitely many linear congruences. Clearing denominators and applying integer row and column operations gives the claim. For $r=0$ this is the constant lattice $\mathbb Z$.
\end{proof}

\begin{example}\label{ex:order}
Take \eqref{eq:actual} and $a=1$. At $p\ge5$ a class in \eqref{eq:localw} gives the empty product, so $b$ must be $p$-integral on every nonnegative integer. At $2,3$ the test is integrality of $(X+1)b$. For example $t(E+2)/2$ is integral. At shift two at the prime $5$, the two factors are $5(X+1)/2$ and $5(X+2)/2$. At least one of $X+1,X+2$ is a unit at each $5$-adic point. Thus $5b$ must take $5$-integral values, and this suffices at that prime. In particular the global operator $t^2/5$ acts integrally. At $n=1$, it gives the coefficient $H_3/(5H_1)$, a $5$-adic unit. The extra denominator has removed the cost of the individual step from $1$ to $2$ at this prime.
\end{example}

\section{The size of the integral operator ring}\label{sec:size}

The polynomial dependence on each input has consequences for the ring itself. We first study one-sided ideals of the noncommutative ring. Section~\ref{sec:ideals} then turns to its action on the original commutative ring.

\begin{theorem}\label{th:ring}
The order of the product of two nonzero operators in $D(A)$ is the sum of their orders. The ring is a domain with unit group $\{1,-1\}$, centre $\mathbb Z$ and Jacobson radical zero. If $r\ge1$, it is neither left nor right Noetherian and there is no finite set of operators which, together with all multiplications, generates it as a ring.
\end{theorem}

\begin{proof}
Rationalization preserves the order, since all rational inputs and multipliers are integer fractions of elements of $A$. In characteristic zero the highest iterated commutator of an operator of order $d$ is a nonzero symmetric $d$-multilinear map to multiplication operators. Indeed the multipliers commute, and one commutator more vanishes. By polarization some diagonal value is nonzero. For two nonzero operators $P,Q$ of orders $d,e$, respectively, choose a common multiplier $x$ giving nonzero diagonal values for both. One can take a rational linear combination of two separate witnesses, since the two resulting polynomials in the combination parameter are nonzero. Applying $d+e$ commutators with $x$ to $PQ$ gives the product of the two values times $\binom{d+e}d$ by the Leibniz rule. This is nonzero in the polynomial domain. A further commutator always vanishes, proving additivity. This reasoning includes order zero with the empty commutator.

A unit must have order zero, hence be multiplication by a unit of $A$. The units of $B$ are rational constants and $A\cap\mathbb Q=\mathbb Z$. The Jacobson radical is zero since $1-kP$ would have to be a unit for every integer $k$ for each element $P$ in the radical. A central operator commutes with all multiplications, so is itself a multiplication. Commuting with $E_i$ forces absence of all $t_i$, and commuting with every $\partial_{z_j}$ forces the multiplier to be constant.

For the last assertions set $r\ge1$ and take the diagonal block at distinguished exponent $n$, an endomorphism of the group $\Gamma$. This block projection is a ring homomorphism on $D(A)$ since no exponent decreases. For
\[
 B_j=\binom{E_1}{2^j}\qquad (j\ge0)
\]
the block at $n=2^k\epsilon_1$ is zero modulo $2$ for $j<k$ and is the identity for $j=k$. Thus the left ideals generated by $B_0,\ldots,B_k$ increase strictly with $k$, and so do the right ideals.

Finally an operator of order at most $d$ has each diagonal entry in the $\Gamma$ basis given by an integer-valued polynomial in $n$ of degree at most $d$ by Theorem~\ref{th:entries} and its proof. For a prime $p>d$ these entries modulo $p$ depend only on $n\bmod p$, by expansion in binomial polynomials. The same property holds for all multiplications and is preserved by sums and products since the diagonal block maps are homomorphisms. Any proposed finite set of extra operators has a common order bound $d$. But $\binom{E_1}p$ separates $0$ and $p\epsilon_1$ modulo $p$.
\end{proof}

In particular the existence of a nonzero Jacobson radical after pointwise closure, proved in Section~\ref{sec:pointwise}, reflects a real change of rings. A useful intermediate case is rationalization.

\begin{proposition}
If $J$ is finite, the image of $D(A)\otimes\mathbb Q$ in $D_{\mathbb Q}(B)$ consists exactly of operators preserving $t_i^bB$ for every $i$ and $b\ge0$. It is generated over $B$ by the $E_i$ and $\partial_{z_j}$.
\end{proposition}
\begin{proof}
The preservation statement follows from Theorem~\ref{th:entries}. For the converse, iterated commutators with the $z_j$ still preserve the specified ideals. The proof of \eqref{eq:normal} applies over $\mathbb Q$, and preservation excludes every negative shift on the restricted inputs. Only finitely many terms occur. After clearing rational polynomial denominators the resulting expression lies in $D(A)$, since the indicated generators do. This proves both claims.
\end{proof}

The finite-variable qualification cannot simply be removed from this rationalization assertion. For an infinite sequence of distinct $z_j$, the rational derivation sending $z_j$ to $1/j$ for $j=1,2,\ldots$ and all other variables to zero preserves the indicated ideals. There is no common integer denominator for its values on $A$.

\section{Stable ideals and finite generation}\label{sec:ideals}

Let $D=D(A)$. For a positive integer $N$, stability on $A/NA$ refers to the induced action of $D$, which exists by $\mathbb Z$-linearity. For each prime let $F_p(n)$ be the vector of all $F_{p,h_{i,p},s}(n_i)$ with $h_{i,p}<p$ and $1\le s<h_{i,p}$. Then
\begin{equation}\label{eq:order}
 p\nmid C(n,m)\quad\Longleftrightarrow\quad
 F_p(n)\le F_p(m)\qquad(n\le m).
\end{equation}

\begin{theorem}\label{th:stable}
The stable ideals of $A$ are exactly the subgroups
\begin{equation}\label{eq:stable}
 I=\bigoplus_{n\in\mathbb N^r} e_n u_n\Gamma,\qquad
 e_n\in\mathbb N,\qquad e_m\mid e_n C(n,m)\quad(n\le m).
\end{equation}
The sequence $(e_n)$ is unique. For nonzero $I$ set $U=\{n:e_n>0\}$ and let $M$ be its finite set of minimal elements. Then $I$ is finitely generated over $D$ if and only if, outside a finite set of primes independent of $m$,
\begin{equation}\label{eq:fgcrit}
 v_p(e_m)=\min_{\substack{n\in M\\ n\le m}}v_p(C(n,m))
 \qquad\text{for every }m\in U .
\end{equation}
In that event $I$ is cyclic over $D$.
\end{theorem}

\begin{proof}
The finite selectors in Theorem~\ref{th:entries} split each element of $I$ into its individual terms within $I$. At fixed $n$ we may change either divided power index to any other with coefficient one. Thus the allowed coefficients at $n$ form one ideal $e_n\mathbb Z$ independent of the divided power index. Theorem~\ref{th:entries} gives precisely the divisibilities in \eqref{eq:stable}, in both directions.

The set $U$ is upward closed because $C(n,m)>0$. We use the elementary fact that a subset of $\mathbb N^d$ has finitely many minimal elements and every point dominates one of them. Indeed from any infinite sequence one may extract a subsequence nondecreasing in the first coordinate, then in the second, and so on. This precludes infinitely many incomparable elements. Descent to a minimal element terminates by the sum of the coordinates.

If $I$ is finitely generated, we may take as generators the elements $e_n u_n$ for a finite set $K\subset U$ containing $M$, by including the indices in the supports of the original generators. The entry theorem gives
\begin{equation}\label{eq:gcd}
 e_m=\gcd_{\substack{n\in K\\ n\le m}}e_n C(n,m)\qquad(m\in U).
\end{equation}
Choose $p$ outside a finite set so that it divides none of the $e_n$ for $n\in K$ and each $h_{i,p}$ exceeds every corresponding $n_i$ for $n\in K$. In this range, $n'\le n$ in $K$ implies $F_p(n')\le F_p(n)$ by \eqref{eq:residue}, since only $j=0$ contributes. Thus $v_p(C(n',m))\le v_p(C(n,m))$ whenever $n\le m$. The minimum valuation in \eqref{eq:gcd} is already attained on $M$, proving \eqref{eq:fgcrit}.

Conversely, enlarge the finite exceptional set of primes in \eqref{eq:fgcrit} to include every prime dividing $e_n$ for some $n\in M$. For each exceptional $p$ consider the vectors
\[
   \big(n,F_p(n),v_p(e_n)\big)\qquad(n\in U).
\]
Add the indices of their finitely many minimal elements to $M$ for all exceptional primes, obtaining a finite set $K$. Fix $m\in U$. At an exceptional $p$ a minimal vector below the one for $m$ gives $n\in K$ with $n\le m$, $p\nmid C(n,m)$ and $v_p(e_n)\le v_p(e_m)$. By \eqref{eq:stable} the valuations are equal. At every other prime the correct minimum is attained on $M$ by assumption, and \eqref{eq:stable} rules out any smaller value. Thus \eqref{eq:gcd} holds. Theorem~\ref{th:entries} and integer combinations show that $I$ is generated by $e_n u_n$ for $n\in K$. The finite selectors recover these elements separately from their sum, so this sum generates $I$.
\end{proof}

\begin{corollary}\label{cor:quot}
For $N\ge2$, stable ideals of $A/NA$ correspond to the sequences in \eqref{eq:stable} with $e_n\mid N$ for all $n$. Every such ideal is cyclic for the induced action. For $N=p$ prime, they are precisely the spans of $u_nz^{[\alpha]}$ with arbitrary $\alpha$ and $n$ in an upward closed subset for the partial order
\[
  n\preceq_p m\quad\Longleftrightarrow\quad
  n\le m\ \text{ and }\ F_p(n)\le F_p(m).
\]
For $N=p^a$, the exponents $b_n=v_p(e_n)$ in $[0,a]$ satisfy precisely
\[
 b_m-b_n\le \sum_i c_{p,h_{i,p}}(n_i,m_i)\qquad(n\le m).
\]
\end{corollary}
\begin{proof}
Take inverse images under reduction. The condition $NA\subset I$ is equivalent to $e_n\mid N$ for every $n$. Here $M=\{0\}$ and $C(0,m)=1$, so \eqref{eq:fgcrit} holds outside the primes dividing $N$. Apply \eqref{eq:order} for the prime case and take valuations for prime powers.
\end{proof}

\section{Three digits and a quotient of the Tate ideal}

We return to \eqref{eq:actual}, with one distinguished variable $t$. The ideal $J_t=A\cap tB$ is the direct sum of all $u_m\Gamma$ for $m\ge1$. It is stable by Theorem~\ref{th:entries}. Let $Dt$ denote its cyclic submodule generated by $t$. For each $p\ge5$ define
\[
 \mathcal B_p=\{m\ge1:\text{ all base-}p\text{ digits of } m
                         \text{ belong to }\{0,(p-1)/2,p-1\}\}.
\]
For example $\mathcal B_5$ begins with $2,4,10,12,14,20,22,24,50$.

\begin{theorem}\label{th:digits}
There is a canonical decomposition into $D$-submodules
\[
 J_t/Dt=\bigoplus_{p\ge5} V_p,
 \qquad
 V_p\simeq\bigoplus_{m\in\mathcal B_p} u_m(\Gamma/p\Gamma)
 \quad\text{as additive groups}.
\]
In these coordinates each nonzero $D$-submodule of $V_p$ is exactly a tail, obtained by retaining $m\ge b$ for one $b\in\mathcal B_p$. All such tails occur. Consequently the stable ideals between $Dt$ and $J_t$ are in bijection with
\[
 \prod_{p\ge5}(\mathcal B_p\cup\{\infty\}),
\]
where $\infty$ denotes the zero submodule. Such an ideal is finitely generated over $D$ precisely when only finitely many choices are finite. In particular $J_t$ is not finitely generated over $D$, and the displayed interval contains continuum many stable ideals.
\end{theorem}

\begin{proof}
By Theorem~\ref{th:entries}, the coefficient ideal of $Dt$ at $m\ge1$ is $C(1,m)\mathbb Z$. At $p\ge5$ we have $F_{p,1}(1)=1$ and $F_{p,s}(1)=0$ for $s>1$. Therefore $v_p(C(1,m))=1$ precisely when $F_{p,1}(m)=0$, and otherwise it is zero. The vanishing condition says that every $\lfloor m/p^j\rfloor$ is divisible by $h=(p-1)/2$. Taking differences of each quotient with $p$ times the next shows that every digit is divisible by $h$. The converse follows by recombining the digits. The available digits are $0,h,2h$. Thus
\[
 C(1,m)=\prod_{\substack{p\ge5\\ m\in\mathcal B_p}}p .
\]
The product is finite since $p\le 2m+1$. Coefficient reduction and the Chinese remainder theorem prove the stated decomposition. Its $p$-summand is the subgroup killed by $p$, so every submodule splits over the summands by integer multiplication on each finite support.

At all $m\in\mathcal B_p$ the entire vector $F_p(m)$ vanishes. Hence between two such exponents in increasing order the allowed coefficient is a unit modulo $p$ by \eqref{eq:order}. The finite selectors and the arbitrary changes of divided power index give the full tail from any nonzero coefficient at its initial exponent. Conversely no exponent can decrease. This proves the assertion about submodules. Each nonzero tail is cyclic, and any finite generating set of a submodule of the direct sum involves only finitely many primes. Lifting generators and adjoining $t$ proves the finite generation criterion. The cardinality statement follows since there are countably many primes and at least two choices at each.
\end{proof}

\section{Higher Tate ideals and digit sets}\label{sec:higher}

The quotient in Theorem~\ref{th:digits} is the first in a family. The general member exhibits more residue states and permits higher prime powers in the torsion. Throughout this section use \eqref{eq:actual}. For $b\ge1$ define
\[
 J_b=A\cap t^bB,\qquad Q_b=J_b/Du_b .
\]
Thus $J_1=J_t$. The quotient is taken using all integral differential operators, and the denominator in $u_b$ is part of the choice of generator. The subgroup $Q_b[p^\infty]$ consists of the elements killed by some power of $p$.

\begin{proposition}\label{prop:higher}
For $p\ge5$ and $m\ge b$ set $c_m=c_{p,h}(b,m)$ with $h=(p-1)/2$. There are canonical additive decompositions
\[
 Q_b=\bigoplus_{p\ge5}Q_b[p^\infty],\qquad
 Q_b[p^\infty]\simeq
   \bigoplus_{m\ge b}u_m\big(\Gamma/p^{c_m}\Gamma\big).
\]
The $p$-part is killed by $p^{1+\lfloor\log_p b\rfloor}$. For $p>2b+1$ it is killed by $p$, and $c_m=1$ exactly when
\begin{equation}\label{eq:digitwindow}
 \lfloor m/p^j\rfloor\bmod h < b\quad\text{for every }j\ge0 .
\end{equation}
In that range the submodules of the $p$-part correspond to the upward closed subsets of the indices in \eqref{eq:digitwindow} with $m\ge b$, ordered by $\preceq_p$.
\end{proposition}
\begin{proof}
The coefficient ideal of $Du_b$ at $m$ is $C(b,m)\mathbb Z$ and every term at that exponent can be isolated. Take the Chinese remainder decomposition as in Theorem~\ref{th:digits}. Each $F_{p,s}(b)$ is at most the number of positive quotients $\lfloor b/p^j\rfloor$, which gives the claimed exponent bound. When $b<h$, one has $F_{p,s}(b)=1$ for $1\le s\le b$ and zero otherwise. Since $F_{p,s}(m)$ decreases weakly in $s$, a loss occurs precisely when $F_{p,b}(m)=0$. This is \eqref{eq:digitwindow}. Now apply the selectors and \eqref{eq:order} to the surviving components. Each allowed transition is realized on its chosen component, since an entry prime to $p$ remains invertible there. A submodule splits over the primary summands by the Chinese remainder theorem on the finite support of each vector.
\end{proof}

One can detect the support in \eqref{eq:digitwindow} by scanning digits starting from the most significant. Start at residue $0$ and update the current residue $s$ upon reading $d$ by
\[
   s\longmapsto ps+d\bmod h=s+d\bmod h .
\]
Keep an input if every new residue is smaller than $b$. These residues are precisely the reductions of the nonempty initial digit strings, that is, of the quotients in \eqref{eq:digitwindow}. For $b=1$ the single available residue gives the three-digit rule. Already for $b=2$ an allowed digit can depend on the previous residue.

\begin{theorem}\label{th:windowcount}
Fix $p>2b+1$. Among $0\le m<p^k$, exactly $(2b+1)^k$ indices pass \eqref{eq:digitwindow}. Thus for $p^k\ge b$ the number of surviving distinguished exponents of $Q_b[p^\infty]$ below $p^k$ is $(2b+1)^k-b$. More generally the number up to $N$ is bounded above and below by positive constant multiples of $N^{\log_p(2b+1)}$ for $N$ sufficiently large.
\end{theorem}
\begin{proof}
From any one of the $b$ admissible residues there are three digits returning to itself, namely $0,h,2h$. To reach each different residue there are two choices of digit because the nonzero classes modulo $h$ each occur twice in $[0,2h]$. Thus at every step the number of choices is $3+2(b-1)=2b+1$. Allowing leading zeros gives the first count. Exclude the $b$ values $0,\ldots,b-1$ for the second assertion and bracket $N$ by two consecutive powers of $p$ for the last.
\end{proof}

\begin{corollary}
For every $b\ge1$ the quotient $Q_b$ has infinitely many nonzero primary summands and $J_b$ is not finitely generated over $D$. For each fixed prime its primary summand is generated by one element over $D$.
\end{corollary}
\begin{proof}
Theorem~\ref{th:windowcount} gives a nonzero summand at every prime $p>2b+1$. A finite generating set in a direct sum of primary submodules can reach only finitely many primes. To prove the last assertion, lift the selected primary summand to the inverse image $I\subset J_b$. Its coefficient at $b$ is the unit ideal. Away from that one prime, the valuations of the coefficients of $I$ equal those of $Du_b$. Apply the finite-generation criterion with the single minimal index $b$ and then pass to the quotient.
\end{proof}

\subsection{The index in a finite range}

There is a cumulative arithmetic effect of the exceptional primes even for $b=1$. On the distinguished line put
\[
 \Delta(N)=\left[\bigoplus_{m=1}^N\mathbb Z u_m:
         Dt\cap\bigoplus_{m=1}^N\mathbb Z u_m\right],
 \qquad A_p(N)=\#(\mathcal B_p\cap[1,N]).
\]
The intersection can be taken inside $A$ with any set $J$. Write $\vartheta(x)=\sum_{p\le x}\log p$, over all primes. All logarithms without a base are natural. The main contribution to the index is from the one-digit exponents. Contributions of any fixed digit length can be separated, but the remaining small primes require care since they can use many digits.

\begin{theorem}\label{th:index}
One has
\[
 \Delta(N)=\prod_{m=1}^N C(1,m),\qquad
 \log\Delta(N)=\sum_{p\ge5} A_p(N)\log p,\qquad
 \log\Delta(N)\sim 3N .
\]
For each fixed integer $l\ge1$ there is the more precise decomposition
\begin{align}
 \log\Delta(N)
  ={}&\sum_{j=1}^l 3^{j-1}
     \left(\vartheta((2N)^{1/j})+\vartheta(N^{1/j})\right)\notag\\
   &+\sum_{5\le p<3^{l+1}}\big(A_p(N)-(3^l-1)\big)\log p
       + O_l\big(N^{1/(l+1)}\big).
 \label{eq:index}
\end{align}
The finite sum in the second line is over primes. In particular
\[
 \log\Delta(N)-\vartheta(2N)-\vartheta(N)
     = A_5(N)\log 5+A_7(N)\log 7+O(N^{1/2}).
\]
\end{theorem}
\begin{proof}
The intersection is diagonal by Theorem~\ref{th:entries}, which gives the product. Use the squarefree factorization of $C(1,m)$ in Theorem~\ref{th:digits} and reverse the finite sums for the second identity.

First consider indices of exactly $j$ base-$p$ digits, with $1\le j\le l$. Write $d=1$ or $2$ for the leading digit divided by $h$. There are $3^{j-1}$ ways to choose the lower digits. Every resulting index lies in
\[
  \left[\frac d2(p-1)p^{j-1},
       \ \frac d2(p-1)p^{j-1}+p^{j-1}-1\right].
\]
In particular it differs from $(d/2)p^j$ by at most $p^{j-1}$. The cutoff $m\le N$ therefore agrees with $p\le(2N/d)^{1/j}$ except for $O_j(1)$ possible integers $p$ near the endpoint. Indeed
$|p^j-X^j|\ge |p-X|p^{j-1}$ for $X\ge0$. The total error is $O_l(\log(2N))$, including adjustment for $2$ and $3$. This proves the first line of \eqref{eq:index} for the short indices.

Among longer indices the primes $5\le p<3^{l+1}$ contribute exactly the second line's finite sum once $N$ is large enough. This follows since $3^l-1$ positive indices use at most $l$ digits for each such prime. Every remaining prime with an index of more than $l$ digits satisfies $hp^l\le N$, so $p=O_l(N^{1/(l+1)})$. Let $p_0$ be the least prime greater than $3^{l+1}$ and put $\alpha=\log_{p_0}3<1/(l+1)$. Choose $\eta>0$ with $\eta+\alpha<1/(l+1)$. For $p_0\le p\le N^\eta$ we have
\[
 A_p(N)\le 3^{1+\lfloor\log_p N\rfloor}\le3N^\alpha .
\]
Hence these terms contribute $O_l(N^{\alpha+\eta}\log(2N))$. For $p>N^\eta$ there are at most $3^{1+1/\eta}$ eligible indices per prime. Their total contribution is $O_l(N^{1/(l+1)})$ by $\vartheta(x)=O(x)$. This proves \eqref{eq:index}. Taking $l=1$ gives the last display. Since $\log_5 3<1$, the prime number theorem $\vartheta(x)\sim x$ \cite{Selberg} yields the asymptotic.
\end{proof}

The remainder after subtracting the two $\vartheta$ terms has fluctuations on the scale $N^{\log_5 3}$. Indeed the $7$-term has smaller order. Along $N=5^k-1$ the normalized remainder tends to $\log 5$ since $A_5(5^k-1)=3^k-1$. Along $N=2\cdot5^k-1$ the count is unchanged, since a positive leading digit at the next place must be at least $2$. Here the normalized remainder tends to $2^{-\log_5 3}\log5$. These statements concern the stated prime sums. Replacing them by $3N$ in this finer comparison would require additional control of the prime number theorem error.

\subsection{A generating function for each prime}

For a fixed prime $p\ge5$ the positive exponents in the first quotient have generating function
\[
 1+\sum_{m\in\mathcal B_p} X^m
     =\prod_{j\ge0}(1+X^{hp^j}+X^{2hp^j}).
\]
The identity follows from uniqueness of the digits. The product converges on the open unit disk and the unit circle is a natural boundary. To verify the latter assertion, take a root of unity $\xi$ of $p$-power order. For $j$ sufficiently large $\xi^{hp^j}=1$. None of the finitely many earlier factors vanishes at $\xi$, since a zero would require a nontrivial cube root of unity of $p$-power order. At $X=r\xi$, $r$ real increasing to $1$, the tail consists of positive factors at least one. Any initial segment of the tail of length $k$ tends to $3^k$, so the absolute value is unbounded along this radius. Such roots are dense on the unit circle, excluding analytic continuation through every arc.

\section{Pointwise closure of the operator ring}\label{sec:pointwise}

The finite prescription in Theorem~\ref{th:entries} determines an operator algebra whose radical can be computed directly. Give $\operatorname{End}_{\mathbb Z}(A)$ the topology of pointwise convergence on the discrete group $A$, and let $\mathcal E$ be the closure of $D(A)$. For $P\in\mathcal E$, draw an arrow $n\to m$ if $P$ has a nonzero entry between some basis vectors with these distinguished indices. The divided power indices are ignored in this graph.

\begin{theorem}\label{th:radical}
The ring $\mathcal E$ consists of all column-finite integral matrices satisfying the entry conditions of Theorem~\ref{th:entries}. Its Jacobson radical consists precisely of the $P$ with no arrow $n\to n$ and no infinite sequence of arrows
\[
 n_1\longrightarrow m_1\le n_2\longrightarrow m_2\le n_3
 \longrightarrow m_3\le\cdots .
\]
For one distinguished variable, this means that the diagonal blocks vanish and the set of source exponents of nonzero entries is bounded.
\end{theorem}

\begin{proof}
A neighbourhood condition on a map prescribes its values at finitely many elements. These elements involve finitely many basis vectors. The finite prescription theorem gives the matrix description, since each individual entry condition is closed. By the Jacobson radical criterion it suffices to decide when $1-QP$ is invertible for every $Q\in\mathcal E$.

Suppose the two exclusions hold. A nonzero matrix contribution to an iterate of $QP$ follows a sequence of arrows of $P$ separated by weak increases. Starting at a fixed basis vector, the tree of such paths with the intermediate basis vectors specified is finitely branching, by column finiteness of both matrices. Its depth is finite, since otherwise one can repeatedly choose a child with unbounded remaining depth, giving a prohibited sequence. Thus $QP$ is locally nilpotent on $A$. The series $\sum_{j\ge0}(QP)^j$ is finite on each input, belongs to $\mathcal E$ by closure and gives a two-sided inverse.

If $P$ has an entry $a\ne0$ from $x$ to $y$ with equal distinguished indices, let $Q$ send $y$ to $3x$ and all other basis vectors to zero. It is allowed since $C(n,n)=1$. The image of $QP$ lies in $\mathbb Z x$, and $(1-QP)x=(1-3a)x$. Any preimage of $x$ must be in $\mathbb Z x$, which is impossible since $|1-3a|>1$.

It remains to treat a prohibited sequence with no diagonal arrows. Choose basis vectors $x_j,y_j$ witnessing its arrows with nonzero entries $a_j$. Their distinguished total degrees increase strictly along each arrow. Passing to a subsequence, arrange that the distinguished degree of $x_{j+1}$ exceeds every distinguished degree in $P x_j$. This is possible by column finiteness, and the inequalities $m_j\le n_{j+1}$ persist. Since $P$ cannot lower distinguished degrees, the only selected $y_i$ occurring in $P x_j$ is $y_j$. Define $Q$ by
\[
 Q y_j=C(m_j,n_{j+1})x_{j+1},
\]
and take it to be zero on the other basis vectors. The matrix description puts $Q$ in $\mathcal E$. A preimage of $x_1$ under $1-QP$ would lie in the span of the $x_j$. On this span $QP$ sends each $x_j$ to a nonzero integer multiple of $x_{j+1}$, which makes a finite preimage impossible. Finally, in one distinguished dimension an unbounded set of sources supplies the indicated sequence by choosing each next source above the last target.
\end{proof}

\section{Intrinsic recovery and isomorphisms}

We now allow the general parameters \eqref{eq:conditions} again. The absence of downward shifts recovers distinguished directions even after all gradings and chosen generators have been forgotten.

\begin{theorem}\label{th:recover}
The stable prime ideals of $A$ contracting to zero in $\mathbb Z$ are exactly
\[
  A\cap (t_i:i\in K)B,\qquad K\subset\{1,\ldots,r\}.
\]
The ring determines the unordered collection of pairs $\{t_i,-t_i\}$, and determines the sequence $(h_{i,p})_p$ attached to each pair. Two rings of the indicated form are isomorphic if and only if their multisets of distinguished sequences agree and the cardinalities of their sets of divided power variables agree.
\end{theorem}

\begin{proof}
Each displayed ideal is prime by passage to the rational polynomial ring, and stable by the entry theorem. Conversely let $\mathfrak q$ be such a stable prime. Its description \eqref{eq:stable} shows that every nonzero $e_n$ is one, since no nonzero integer lies in $\mathfrak q$. Membership of $u_n$ is equivalent to membership of $t^n=H(n)u_n$. By primality this happens exactly when some $t_i\in\mathfrak q$ occurs to a positive power. This proves the classification.

The commutator condition defining differential operators is invariant under conjugation by ring isomorphisms. The minimal nonzero members of this prime list therefore give an intrinsic collection of ideals. Extending to the rationalization gives precisely the principal primes $(t_i)B$. Any generator of such an ideal in $B$ differs from $t_i$ by a rational unit, because the only units of a polynomial ring over $\mathbb Q$ are nonzero constants, even with arbitrarily many variables. The generators lying in $A$ and indivisible by every integer prime in $A$ are exactly $t_i$ and $-t_i$, by $H_i(1)=1$ and the integral basis. The least positive $n$ with $t_i^n\in pA$ is $h_{i,p}$, recovering the whole sequence.

Finally $B/(t_1,\ldots,t_r)B$ is a rational polynomial ring of transcendence degree $|J|$. This determines the cardinality in question. Matching the coordinates of equal sequences and choosing a bijection on the other variables gives an isomorphism whenever these invariants agree.
\end{proof}

The following criterion describes how much freedom remains in a polynomial change of coordinates. Write $A_+$ for the elements with zero constant coefficient.

\begin{lemma}\label{lem:dp}
For every $f\in A_+$ one has $f^a/a!\in A$ for all $a\ge1$. The augmentation $A\to\mathbb Z$ given by taking the constant coefficient is the unique unital homomorphism to $\mathbb Z$.
\end{lemma}
\begin{proof}
For $x\ge1$ let $q=\lfloor x/h\rfloor$. If $q>0$, then
\[
 d_{p,h}(ax)\ge aq+v_p((aq)!)
    \ge a d_{p,h}(x)+v_p(a!),
\]
because $(aq)!/((q!)^a a!)$ counts partitions into unlabelled blocks. If $q=0$, use $d_{p,h}(ax)\ge d_{p,p}(a)=v_p(a!)$. The same partition count handles a positive ordinary divided power exponent. Applying the extra factorial gain in one positive coordinate and superadditivity in all the others proves the claim for basis monomials. The multinomial formula proves it for sums. Any image $b\in\mathbb Z$ of such an $f$ has $p!\mid b^p$ for every prime $p$, hence $b=0$.
\end{proof}

\begin{proposition}\label{prop:auto}
After matching the distinguished variables by a signed permutation of equal sequences, all automorphisms are obtained as follows. Fix the $t_i$ and choose $g_j\in A_+$ as images of the $z_j$. Require both of the following conditions.
\begin{enumerate}
\item The substitution is a polynomial automorphism over $\mathbb Q$.
\item Its linear part on the free abelian group spanned by the variables is an automorphism of that group.
\end{enumerate}
These conditions are necessary and sufficient, also for infinite $J$.
\end{proposition}
\begin{proof}
Necessity follows from Theorem~\ref{th:recover} and Lemma~\ref{lem:dp}, since both the substitution and its inverse have integral linear parts and preserve augmentation. Conversely the choice of the $g_j$ defines an endomorphism of $A$ by Lemma~\ref{lem:dp}. The linear substitution and its inverse preserve $A$ by the same argument. Composing with the inverse linear map reduces the substitution to $z_j\mapsto z_j+R_j$ where every term of $R_j$ has ordinary total degree at least two, and $t_i$ remains fixed.

Let $W_j$ be the rational polynomial inverse images of $z_j$. These have zero constant term and satisfy $W_j=z_j-R_j(t,W)$. Starting from $W_j^{(0)}=z_j$, form
\[
 W_j^{(k+1)}=z_j-R_j(t,W^{(k)}).
\]
Each lies in $A_+$ by the divided power assertion. Each step raises the total degree through which all the approximations agree with $W_j$ by at least one, since each term of $R_j$ has degree at least two. At each finite step each coordinate requires only finitely many substitutions. Every coefficient of the polynomial $W_j$ therefore satisfies the integral basis condition, proving $W_j\in A_+$. Lemma~\ref{lem:dp} gives the inverse on $A$.
\end{proof}

This proves Theorem~\ref{th:opening} by Theorems~\ref{th:entries}, \ref{th:stable}, \ref{th:digits} and \ref{th:recover}. The pair recovered in the one-variable case is invariant under ring isomorphisms. No assertion about a first-order formula for the pair is needed here.

\section{Changing the base}

The restriction on downward shifts depends on the set of primes retained in the base. Write $R=\mathbb Z[S^{-1}]$ for the localization inverting the primes in $S$. An index $i$ will be called exceptional over $R$ if there are infinitely many primes $p\notin S$ with $h_{i,p}<p$.

\begin{proposition}\label{prop:local}
Over $A_R=A\otimes R$ all $R$-linear finite-order differential operators preserve the exponent filtrations of the exceptional indices. For any other index $i$ the operator
\[
 \left(\prod_{\substack{p\notin S\\h_{i,p}<p}}p\right)\partial_{t_i}
\]
preserves $A_R$. In particular, for $r>0$ and any prime $p$, the natural map
\[
 D(A)\otimes\mathbb Z_{(p)}\longrightarrow D_{\mathbb Z_{(p)}}(A_{(p)})
\]
is not surjective.
\end{proposition}
\begin{proof}
For an exceptional index the exclusion of negative shifts in Theorem~\ref{th:entries} uses only the indicated infinite set of primes. For another index the product is finite. In the derivative coefficient $n H_i(n-1)/H_i(n)$ at $n\ge1$, the valuation at a retained prime with $h_{i,p}=p$ is zero. At a retained prime with $h=h_{i,p}<p$ there is no loss unless $h\mid n$, in which case the valuation is $v_p(n)-1-v_p(n/h)=-1$. The stated product clears these losses. Localizing at one prime retains just that prime, whereas every operator in the image of the displayed map still preserves every distinguished exponent filtration.
\end{proof}

\begin{proposition}\label{prop:fibre}
For every prime $p$, the full ring of $\mathbb F_p$-linear finite-order differential operators on $A/pA$ acts simply on $A/pA$. If $r>0$, the action of the reductions of integral operators has proper nonzero stable ideals.
\end{proposition}
\begin{proof}
A divided power variable $z$ reduces to a tensor product of truncated polynomial algebras on $z^{p^j}/(p^j)!$, each with truncation exponent $p$. In fact the product corresponding to the base-$p$ digits of a nonnegative integer is a unit multiple of the divided power of that index by Legendre's formula. The $p$th power of a digit variable acquires valuation one in its divided power coefficient. The same applies at a distinguished index with $h_{i,p}=p$. For $h=h_{i,p}<p$ the corresponding factor over $R=\mathbb Z_{(p)}$ is
\[
  \Gamma_R(w)[t_i]/(t_i^h-pw),\qquad w=t_i^h/p.
\]
Indeed $t_i^b w^k/k!$, $0\le b<h$, has exactly the required denominator at exponent $kh+b$, and the monic relation gives this basis. Modulo $p$ this adds a factor truncated at $h$ and the ordinary digit factors for $w$.

Consequently any nonzero element lies in a finite tensor factor $U$ which is a truncated polynomial algebra in finitely many variables, with nilpotent augmentation ideal $\mathfrak m$. Every $\mathbb F_p$-linear endomorphism of $U$ is a finite-order differential operator. To see this, write multipliers as scalars plus elements of $\mathfrak m$. Scalars commute, and if $\mathfrak m^b=0$, a commutator of length $2b-1$ expands into terms with at least $b$ factors on one side. Extending an operator by the identity on the complementary tensor factors retains the bound by multilinearity of commutators on pure tensors. An endomorphism sending the chosen nonzero element to one proves simplicity. In contrast, the span of all basis vectors with $n_1\ge1$ is proper, nonzero and stable under every reduction of an integral operator when $r>0$.
\end{proof}

\section{Integral operators modulo prime powers}\label{sec:jets}

We first work with the distinguished ring $T$. The matrix-entry theorem describes finitely many columns at once. It does not assert that all admissible infinite columns can be chosen independently in a single finite-order operator. We now describe the relations among these columns after reduction modulo $p^e$.

\subsection{Normalization over the local base}

Fix $p$ and write $X_p=\mathbb Z_p^r$, endowed with the product $p$-adic topology. The ring $\mathbb Z_{(p)}$ consists of rational numbers with denominator prime to $p$, while $\mathbb Z_p$ is its completion. For the current prime define
\[
  L_{i,p}(n)=
   \begin{cases}
     p^q q!,\quad q=\lfloor n/h_{i,p}\rfloor,& h_{i,p}<p,\\
     n!,& h_{i,p}=p,
   \end{cases}
 \qquad
 v_n=\frac{t^n}{\prod_i L_{i,p}(n_i)} .
\]
The $v_n$ form a basis of $T\otimes\mathbb Z_{(p)}$, since $v_p(L_{i,p}(n))=v_p(H_i(n))$. They give a basis modulo every power of $p$ as well. The advantage is that the ratio for any shift is now determined by the polynomials of \eqref{eq:localw} as an equality, including the unit factors. We have
\begin{equation}\label{eq:normalized}
  t^a b(E)v_n
   =W_{p,a,\rho_p(n)}(n)b(n)v_{n+a}.
\end{equation}
In fact each crossing at $n_i+b$ adds the factor $p(n_i+b)/h_{i,p}$ for $h_{i,p}<p$, and the factorial case gives the rising product.

For $x\in X_p$ define
\[
 \ell_a(x)=\min_{\rho\in\mathcal R_p}v_p(W_{p,a,\rho}(x)),
 \qquad
 Z_a=\{x: \ell_a(x)=\infty\},
\]
where $v_p(0)=\infty$. Explicitly,
\begin{equation}\label{eq:zero}
 Z_a=\bigcup_{i: \,h_{i,p}=p}
      \bigcup_{1\le j\le a_i}\{x\in X_p:x_i=-j\}.
\end{equation}
To see this, at a coordinate with $h_{i,p}<p$ the factors $X_i+b$ in the different classes are disjoint, and there are at least two classes. At most one class vanishes at a point. For the factorial coordinates there is just one class. Off $Z_a$ put
\[
 w_{a,\rho}(x)=p^{-\ell_a(x)}W_{p,a,\rho}(x).
\]
Each value belongs to $\mathbb Z_p$ and at least one is a unit. The integer $\ell_a$ is locally constant there, by continuity and the finite minimum, so all $w_{a,\rho}$ are continuous there. We do not require the separate $w_{a,\rho}$ to extend over $Z_a$.

For any discrete ring $R$ let $\operatorname{LC}(X_p,R)$ denote the ring of locally constant functions, and write
\[
 I_a(R)=\{f\in\operatorname{LC}(X_p,R):f|_{Z_a}=0\}.
\]
Such functions have finite image and are constant on the classes modulo a common $p^k$, by compactness. In particular their support is a compact open subset of $X_p\setminus Z_a$.

\begin{lemma}\label{lem:approx}
For a continuous $f:X_p\to\mathbb Q_p$ and $e\ge1$ there is $b\in\mathbb Q[X_1,\ldots,X_r]$ with
\[
    b(x)-f(x)\in p^e\mathbb Z_p\qquad(x\in X_p),
\]
such that $b(n)\in\mathbb Z[1/p]$ for all $n\in\mathbb N^r$.
\end{lemma}
\begin{proof}
This is a finite precision form of binomial interpolation, related to Mahler's expansion \cite{Mahler}. We give the construction to keep control of the other primes. Multiply by $p^k$ for some $k\ge0$ to obtain a continuous $\mathbb Z_p$-valued function. Its reduction modulo $p^{k+e}$ is constant on classes modulo a common $p^l$. The binomial polynomials $\binom{X_i}{p^j}$ are continuous and integral on $\mathbb Z_p$, since they are integral on the dense set $\mathbb N$. Their reductions give the corresponding digits.

For each class choose digits $d_{ij}$ and form the integer-valued polynomial
\[
 Q(X)=\prod_{i=1}^r\prod_{j=0}^{l-1}
  \left(1-\left(\binom{X_i}{p^j}-d_{ij}\right)^{p-1}\right).
\]
It is one modulo $p$ on the class and zero modulo $p$ elsewhere. Choose an exponent $M\ge k+e$ divisible by the order of the unit group modulo $p^{k+e}$. Then $Q^M$ gives the exact class indicator modulo $p^{k+e}$. Combine these polynomials with integer lifts of the desired values and divide by $p^k$. All the claims follow.
\end{proof}

\subsection{All the relations among columns}

Write $R_e=\mathbb Z/p^e\mathbb Z$. Reduction on $T/p^eT$ identifies $D(T)/p^eD(T)$ with its action. Indeed an operator having image in $p^eT$ is divisible in $D(T)$ by $p^e$, by dividing its action and checking commutators in the rationalization. This argument applies also to $A$ and to operators with prescribed finite shift support.

\begin{theorem}\label{th:modular}
As an $R_e$-module,
\begin{equation}\label{eq:modular}
 D(T)/p^eD(T)\simeq\bigoplus_{a\in\mathbb N^r} I_a(R_e).
\end{equation}
The summand at $a$ associated to $f\in I_a(R_e)$ acts by
\[
    v_n\longmapsto f(n)\,w_{a,\rho_p(n)}(n)\,v_{n+a}
                         \pmod {p^e}.
\]
For the product of a shift $a$ with symbol $f$ after a shift $c$ with symbol $g$, the new index is $a+c$. Off $Z_{a+c}$ its symbol is
\begin{equation}\label{eq:cocycle}
  p^{\ell_{a+c}(x)-\ell_c(x)-\ell_a(x+c)}
          f(x+c)g(x).
\end{equation}
The exponent is nonnegative, and the symbol is extended by zero on $Z_{a+c}$.
\end{theorem}
\begin{proof}
First take $b\in U_a$. The functions $W_{p,a,\rho}b$ are integral on $X_p$ by Proposition~\ref{prop:test}. Off $Z_a$ set $f(x)=p^{\ell_a(x)}b(x)$. This is integral because the minimum is achieved, and continuous since $\ell_a$ is locally constant. Extend $f$ by zero on $Z_a$. At any point there, every polynomial $W_{p,a,\rho}$ vanishes, so $\ell_a$ tends to infinity while $b$ is bounded on the compact space. This proves continuity at the remaining points. Reduction modulo $p^e$ gives the prescribed action by \eqref{eq:normalized}. In particular $Z_a$ does not meet the nonnegative inputs.

To see uniqueness, suppose this action vanishes. For every $\rho$ the set of nonnegative inputs with index $\rho$ is dense in $X_p$. The product $fw_{a,\rho}$ is continuous off $Z_a$, so it vanishes there modulo $p^e$ for all $\rho$. At every such point a component $w_{a,\rho}$ is a unit, forcing $f=0$. The distinct shifts have disjoint entries, which proves injectivity on their direct sum.

Conversely, lift a given $f\in I_a(R_e)$ to a locally constant integer-valued function $\widetilde f$ on $X_p$ with the same support. Define
\[
   b_0(x)=
    \begin{cases}
      p^{-\ell_a(x)}\widetilde f(x),&x\notin Z_a,\\
      0,&x\in Z_a.
    \end{cases}
\]
This is continuous since the support is compact and disjoint from $Z_a$. Apply Lemma~\ref{lem:approx} to $b_0$. For the resulting $b$, all $W_{p,a,\rho}b$ are integral on $X_p$ since the corresponding products with $b_0$ are integral. At primes other than $p$, the integer arguments of $b$ have integral values locally. Hence $b\in U_a$, and the approximation realizes $f$ modulo $p^e$.

For composition let $\rho+c$ denote the updated residues, keeping $*$ fixed. Direct multiplication in the local normalization gives the polynomial identity
\[
 W_{p,a+c,\rho}(X)=W_{p,c,\rho}(X)W_{p,a,\rho+c}(X+c).
\]
Taking minimum valuations gives the stated nonnegative exponent. Formula \eqref{eq:zero} gives $Z_{a+c}=Z_c\cup\{x:x+c\in Z_a\}$. Therefore the product of the two functions vanishes in a neighbourhood of this union. Dividing by the normalizing powers of $p$ and using the action proves \eqref{eq:cocycle}.
\end{proof}

For $a=0$ this is the usual algebra of locally constant functions. In a single variable with $h=p$, a positive shift uses functions vanishing on $-1,\ldots,-a$, and the exponent in \eqref{eq:cocycle} is always zero where defined. When $h<p$, there are no forced zeros in the symbol itself. Instead several classes must be handled with the same value of $f$, and some of the resulting entries can vanish.

\begin{example}\label{ex:modular}
At $p=5$, $h=2$, $a=1$, the two polynomials in residue order $0,1$ are $1$ and $5(X+1)/2$. The minimum valuation is zero everywhere. Thus, modulo $5$, at even sources all locally constant $5$-adic functions can occur, and at odd sources every entry vanishes. Modulo $25$ the values at even sources determine the values at odd sources as well, since the even nonnegative integers are dense in $\mathbb Z_5$. For $a=2$, the normalized components are $(X+2)/2$ and $(X+1)/2$. In this case one can have a nonzero shift by two from an odd source even modulo $5$. In fact the product of any two operators of shift one vanishes modulo $5$, since the excess valuation in \eqref{eq:cocycle} is one. This explains why the individual shift by two in Example~\ref{ex:order} is relevant.
\end{example}

\subsection{Completion in the coefficient topology}

The pointwise closure in Section~\ref{sec:pointwise} allows arbitrary changes at progressively higher columns. Completion in powers of $p$ instead asks for one precision simultaneously on all columns. Let $\widehat D_p(T)=\varprojlim_e D(T)/p^eD(T)$.

\begin{corollary}\label{cor:completion}
The completed ring consists of families of continuous functions
\[
 (f_a:X_p\longrightarrow\mathbb Z_p)_{a\in\mathbb N^r},\qquad
 f_a|_{Z_a}=0,\qquad
 \#\{a:f_a\not\equiv0\bmod p^e\}<\infty\quad(e\ge1).
\]
Multiplication is convolution over $a+c$ with factors \eqref{eq:cocycle}. On the completion of the lattice $T$ the operator norm equals $\sup_{a,x}|f_a(x)|_p$, with $|p|_p=p^{-1}$ and the supremum norm on coefficients in the basis $v_n$.
\end{corollary}
\begin{proof}
The isomorphisms \eqref{eq:modular} commute with reduction since they are defined by the same normalized components for all $e$. Their inverse limit is exactly the displayed family. Each output shift receives only finitely many products, and reduction of the family conditions ensures the same conditions on a product. The completed lattice consists of coefficient sequences tending to zero outside finite sets modulo each $p^e$. The operators preserve it by reduction and passage to the limit. Every normalized component has norm at most one. Conversely choose $a,x$ with $f_a(x)\ne0$ and a component $\rho$ at which $w_{a,\rho}(x)$ is a unit. There are nonnegative inputs $n$ of this class arbitrarily close to $x$, so $|f_a(n)w_{a,\rho}(n)|_p=|f_a(x)|_p$ for a suitable $n$. Applying the operator to $v_n$ proves the opposite norm bound. No other shift contributes to this entry.
\end{proof}

\section{The radical after reduction and the simple modules}\label{sec:primitive}

In this section use the full ring $A=T\otimes\Gamma$. For a finite set of divided power variables every operator has only finitely many distinguished shifts. For infinite $J$ this can fail, as \eqref{eq:normal} permits the shifts to vary with the differentiation index. Accordingly let
\[
 D^{\mathrm b}(A)=\{P\in D(A):\text{only finitely many distinguished
 shifts occur in }P\}.
\]
This is a subring since shifts add. It contains all multiplications, allows dependence on infinitely many divided power variables, and equals $D(A)$ if $J$ is finite. Denote by $D^+(A)$ the ideal of $D(A)$ with all diagonal blocks zero, and write $D^{\mathrm b,+}(A)=D^{\mathrm b}(A)\cap D^+(A)$. The word diagonal refers only to the distinguished indices. A block at a fixed $n$ acts on $\Gamma$.

\subsection{The ordinary divided power directions}

\begin{lemma}\label{lem:simple}
For any $J$ the ring $R_p^\Gamma=D(\Gamma)/pD(\Gamma)$ is simple, with centre $\mathbb F_p$. If $J$ is finite it is anti-isomorphic to $D_{\mathbb F_p}(\mathbb F_p[x_j:j\in J])$.
\end{lemma}
\begin{proof}
Reduction acts faithfully on $\Gamma/p\Gamma$ by division of operators as above. Start with a nonzero element of a two-sided ideal. If it fails to commute with a multiplication, take a nonzero such commutator. Repetition terminates because the order is finite. The resulting nonzero operator commuting with all multiplications is multiplication by its value at $1$. Write this value as a finite sum of divided power basis terms. Commutators with $\partial_{z_j}$ differentiate the multiplier. Applying the differentiations belonging to a maximal index in the support, in coordinatewise order, leaves a nonzero scalar. Hence the ideal is the entire ring. A central element must likewise be a multiplication, and the only multipliers killed by every $\partial_{z_j}$ are constants.

For finite $J$ pair $z^{[\alpha]}$ with $x^\beta$ by $\delta_{\alpha,\beta}$. Under transposition $\partial_{z_j}$ becomes multiplication by $x_j$, and multiplication by $z^{[\nu]}$ becomes the Hasse derivative
\[
 x^\beta\longmapsto \binom{\beta}{\nu}x^{\beta-\nu},
\]
zero for $\nu\not\le\beta$. These transposes act on polynomials since the generators have at most one nonzero entry in each row. By \eqref{eq:normal} with $r=0$ they suffice for every operator on the left. The commutator expansion applied to $x^\beta$ over the finite field expresses any differential operator of order at most $d$ as a finite sum of multiplications times Hasse derivatives of order at most $d$, without dividing by factorials. This proves surjectivity, and the pairing is nondegenerate. The polynomial operator rings in this description have an extensive module theory, for example \cite{Bavula}. The preceding simplicity proof does not require $J$ to be finite.
\end{proof}

\subsection{Diagonal blocks and uniform bounds}

For $P\in D(A)$ let $P_{n,a}$ be the $\mathbb Z$-linear map on $\Gamma$ determined by taking the $u_{n+a}$ coefficient of $P(u_nf)$. The family of projections $P\mapsto P_{n,0}$ is multiplicative. For a fixed $a$ define
\[
    B_a(n)=\frac{H(n)}{H(n+a)}P_{n,a}.
\]
This is a map into rational operators on $\mathbb Q[z_j:j\in J]$. Commuting with $z$ multipliers shows that $P_{n,a}$ has order bounded by that of $P$ on $\Gamma$.

\begin{lemma}\label{lem:bounded}
Let $P$ have order at most $d$. Then $B_a(n)$ is a polynomial of total degree at most $d$ in $n$, with operator coefficients. For each $a$ there is a positive integer $M(a,d)$ independent of $P$ and $J$ such that
\[
    M(a,d)\,B_a(n)\ \in D(\Gamma)
             \qquad(n\in\mathbb N^r).
\]
One can take $M(0,d)=1$.
\end{lemma}
\begin{proof}
The polynomial dependence follows entry by entry from the proof of Theorem~\ref{th:entries}. Interpolation on $0\le n_i\le d$ gives one identity of operators, since the same binomial interpolation coefficients apply to all entries. In particular its operator coefficients in the binomial basis are integer linear combinations of the values $B_a(n)$ on this box. Take $M(a,d)$ to be the least common multiple of the integers $H(n+a)/H(n)$ on the box. After multiplication by this integer all the box values, and thus all the binomial coefficients of the polynomial, belong to $D(\Gamma)$. Evaluating in the binomial basis proves the assertion for every $n$.
\end{proof}

\begin{proposition}\label{prop:diag}
For $e\ge1$, put $R_{p^e}^\Gamma=D(\Gamma)/p^eD(\Gamma)$. Taking diagonal blocks modulo $p^e$ induces isomorphisms
\begin{align*}
 D(A)/(D^+(A)+p^eD(A))
   &\simeq\operatorname{LC}(X_p,R_{p^e}^\Gamma),\\
 D^{\mathrm b}(A)/(D^{\mathrm b,+}(A)+p^eD^{\mathrm b}(A))
   &\simeq\operatorname{LC}(X_p,R_{p^e}^\Gamma).
\end{align*}
The codomain uses the discrete topology on $R_{p^e}^\Gamma$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:bounded} the diagonal is a finite binomial polynomial with coefficients in $D(\Gamma)$. Its reduction gives a locally constant function by continuity of each binomial polynomial modulo $p^e$. Products are computed pointwise by the absence of negative shifts. Conversely a locally constant function is a finite sum of class indicators times fixed operators in $R_{p^e}^\Gamma$. Lift these operators to $D(\Gamma)$ acting independently of distinguished variables, and use the indicator polynomials in the proof of Lemma~\ref{lem:approx} applied to $E$. All these lifts have only shift zero.

For the kernel, the shift-zero part of any operator belongs to $D^{\mathrm b}(A)$ by \eqref{eq:normal}. If its reduction vanishes on all diagonal blocks then dividing this part by $p^e$ gives an integral finite-order operator of the same shift. The rest belongs to the positive-shift ideal, as required.
\end{proof}

\begin{lemma}\label{lem:period}
Fix $p$, $e\ge1$, an order bound $d$ and a finite set of shifts. There is a common $k\ge0$ such that modulo $p^e$ every operator within these bounds preserves all the blocks of the distinguished indices cut out by the intervals
\[
   j_i h_{i,p}p^k\le n_i < (j_i+1)h_{i,p}p^k,
   \qquad j_i\in\mathbb N,\quad 1\le i\le r .
\]
Each block includes all divided power indices.
\end{lemma}
\begin{proof}
Choose $k$ such that $k+1\ge e+v_p(M(a,d))$ for every allowed shift $a$. The denominator valuations have the expansion
\[
 d_{p,h}(n)=\sum_{j\ge0}\left\lfloor\frac{n}{hp^j}\right\rfloor
\]
by Legendre's formula, including when $h=p$. If $n_i$ and $n_i+a_i$ lie in different indicated intervals, the increment of each summand with $0\le j\le k$ is at least one, since a crossed multiple of $h_{i,p}p^k$ is a multiple of every smaller period. Thus $v_p(H(n+a)/H(n))\ge k+1$. By Lemma~\ref{lem:bounded} the entries of $P_{n,a}$ are divisible by $p^e$. This rules out all transitions between distinct blocks.
\end{proof}

\subsection{Primitive ideals}

An ideal is locally nilpotent here if for every finite subset all sufficiently long products of members of that subset are zero. No uniform length is required as the finite set varies.

\begin{theorem}\label{th:primitive}
Let $J$ be arbitrary and let $R=D^{\mathrm b}(A)/p^eD^{\mathrm b}(A)$. Its Jacobson radical is the locally nilpotent ideal of elements whose diagonal blocks vanish modulo $p$. There is a natural isomorphism
\begin{equation}\label{eq:semisimple}
 R/\operatorname{Jac}(R)\simeq
          \operatorname{LC}(X_p,R_p^\Gamma).
\end{equation}
Every simple left $R$-module is obtained by evaluation at a unique $x\in X_p$ followed by a simple left $R_p^\Gamma$-module. The primitive ideals, with the hull-kernel topology, form a space homeomorphic to $X_p$.
\end{theorem}
\begin{proof}
For a finite set of positive-shift operators, take a common order bound and the union of the shift sets. Lemma~\ref{lem:period} puts all their reductions in the same blocks. Each step strictly increases $\sum_i n_i$ in each nonzero transition, and within a block the variation of this sum is bounded by $\sum_i(h_{i,p}p^k-1)$ independently of the block. A product of greater length vanishes. Thus the positive-shift ideal is locally nilpotent modulo $p^e$. For any finite set with diagonal zero modulo $p$, write each member as a positive-shift operator plus $p$ times a diagonal operator, using the kernel argument of Proposition~\ref{prop:diag}. Apply the common block bound to all these operators. In each product expansion a term with at least $e$ diagonal factors vanishes. A sufficiently long remaining term has too many strictly increasing steps. This proves local nilpotence of the kernel of \eqref{eq:semisimple}. In particular it is a nil ideal, hence lies in the Jacobson radical, since for any element $x$ of this ideal and $y\in R$ the element $yx$ is nilpotent.

Proposition~\ref{prop:diag} identifies the quotient by that kernel. The intersection of the evaluation kernels on the function ring is zero. Each evaluation maps onto the simple nonzero ring $R_p^\Gamma$ by Lemma~\ref{lem:simple}, and composing with any simple module of that ring gives a faithful representation of the evaluated ring. Thus the intersection of the corresponding annihilators is zero in the function ring, proving \eqref{eq:semisimple}.

For any simple module over this function ring, central idempotents given by indicators of open and closed sets act either by zero or by one. Among the classes modulo $p^j$, precisely one indicator acts by one. These selected classes are nested as $j$ grows and have a unique common point $x\in X_p$. A function vanishing at $x$ vanishes on one such class, hence acts by zero. The module factors through evaluation there, and its annihilator equals the evaluation kernel by simplicity of $R_p^\Gamma$. The preimage in $X_p$ of the set of primitive ideals containing a specified collection of operators is the intersection of the zero sets of their symbols modulo the radical, hence closed. Conversely every closed subset of $X_p$ is the common zero set of indicators of open and closed subsets in its complement. This proves the homeomorphism.
\end{proof}

\begin{corollary}
If $J$ is empty, every simple module of $D(T)/p^eD(T)$ has dimension one over $\mathbb F_p$, and every finitely generated subalgebra of this ring is finite as a set. For arbitrary $J$ the ring $D^{\mathrm b}(A)/p^eD^{\mathrm b}(A)$ has the same simple modules as its diagonal quotient. If $r>0$, its radical is not nilpotent.
\end{corollary}
\begin{proof}
For $T$ the diagonal quotient modulo the radical is $\operatorname{LC}(X_p,\mathbb F_p)$. For the assertion about finite subalgebras take a common shift set and order bound for the generators. Split each generator into its diagonal part and positive-shift part. The diagonal parts generate a finite ring since finitely many functions with values in $R_e$ factor through a common finite partition. Lemma~\ref{lem:period} supplies a uniform bound on the number of strictly increasing steps in a nonzero product of these parts. Therefore the generated algebra is additively spanned over the finite ring $\mathbb Z/p^e\mathbb Z$ by a finite list of products alternating diagonal coefficients and boundedly many positive-shift factors.

The simple module assertion follows from the theorem. For non-nilpotence choose one distinguished index. In its factor modulo $p$, Proposition~\ref{prop:fibre} gives infinitely many independent truncated variables at the different digit positions. Multiplications by distinct such variables are reductions of positive-shift multiplications, using local units to pass to the integral basis. Their product is nonzero for arbitrarily many distinct choices.
\end{proof}

\subsection{Why an infinite family of variables matters}

The full operator ring and its bounded-shift subring have equal pointwise closures. Indeed the finite column construction in Theorem~\ref{th:entries} uses only finitely many shifts. Their radicals after reduction need not agree.

\begin{proposition}\label{prop:infinite}
Suppose $r>0$ and $J$ is infinite. In $D(A)/pD(A)$ the kernel of the diagonal map to $\operatorname{LC}(X_p,R_p^\Gamma)$ strictly contains the Jacobson radical. This kernel contains a first-order derivation whose reduction is not in the radical.
\end{proposition}
\begin{proof}
The radical is contained in the kernel since the diagonal quotient has zero radical. Choose distinct variables $z_0,z_1,\ldots$ and put $a_j=h_{1,p}p^j\epsilon_1$ for $j\ge0$. Consider
\[
     P=\sum_{j\ge0}u_{a_j}z_{j+1}\partial_{z_j}.
\]
Only finitely many terms act on each polynomial. This is a derivation with zero diagonal and unbounded shifts. The product $u_{a_0}\cdots u_{a_{k-1}}$ is nonzero modulo $p$ for every $k$. For $h_{1,p}<p$ it uses distinct divided power digits of $w=t_1^{h_{1,p}}/p$. For $h_{1,p}=p$ it uses distinct digits of $t_1$, starting at position one. This also follows from the additivity of the valuation of $H$ on this particular sum of indices.

If $1-P$ were invertible modulo $p$ its action on $A/pA$ would have a preimage of $z_0$. Project that preimage to ordinary degree one in the $z$ variables, which commutes with $P$. Comparing the coefficients of $z_j$ in order forces them to be $1,u_{a_0},u_{a_0}u_{a_1},\ldots$. This is impossible for an element of $A/pA$, which has finite support. Thus $P$ is outside the radical.
\end{proof}

In particular one cannot pass from finite-variable simple module results to the full infinite-variable ring by identifying that ring with the union of the finite-coordinate ones. The bounded-shift theorem does allow infinitely many coefficients and divided power directions while retaining a uniform bound in the distinguished directions.

\section{Projective modules over the reduced operator rings}\label{sec:projective}

This section concerns finite projective right modules over the \emph{operator} ring. Write $V(R)$ for the commutative monoid of their isomorphism classes under direct sum, with distinguished element $[R]$. Its group completion is $K_0(R)$. Assume throughout this section that $s=|J|$ is finite. Put
\[
   \Lambda_s=
   \begin{cases}
       \mathbb Z,&s=0,\\
       \mathbb Z[1/p],&s>0,
   \end{cases}
 \qquad \Lambda_s^+=\{u\in\Lambda_s:u\ge0\}.
\]

\begin{theorem}\label{th:projective}
For $R=D(A)/p^eD(A)$ with $e\ge1$, and also for $R=\varprojlim_e D(A)/p^eD(A)$, one has
\[
   V(R)\simeq\operatorname{LC}(X_p,\Lambda_s^+),\qquad
   K_0(R)\simeq\operatorname{LC}(X_p,\Lambda_s).
\]
The class of the free rank-one module corresponds to the constant function one. In particular finite projectives cancel, and a projective is free if and only if its function is constant with value a nonnegative integer.
\end{theorem}

\begin{proof}
\emph{Passing to the quotient.}
For the finite reductions, let $I$ be the radical in Theorem~\ref{th:primitive}. Reduction identifies $V(R)$ with $V(R/I)$. We include the details since these rings need not be Noetherian. If an idempotent matrix modulo $I$ is lifted to a matrix $X$, then $X^2-X$ is nilpotent as a matrix. Its entries are a finite subset of a locally nilpotent ideal. Replacing $X$ by $3X^2-2X^3$ preserves its reduction and squares the order of the error in the sense that the new error is divisible as a polynomial by $(X^2-X)^2$. Iteration gives an idempotent lift. Two finite projectives which become isomorphic modulo $I$ were already isomorphic. Lift the isomorphism and its inverse by projectivity. Both compositions are the identity modulo $I$, hence invertible. Indeed on adding complementary summands this reduces to inverting the identity plus a matrix over $I$, which is possible by a finite geometric sum. The two original maps are therefore isomorphisms.

For the inverse limit first reduce modulo $p$. The kernel consists of compatible elements with zero first component, and a product of $j$ such elements vanishes modulo $p^j$. This is true for matrices as well. The same lifting argument works with convergent iterations and geometric series, using completeness of the inverse limit. The projection onto the first component is surjective, since all transition maps are surjective. Now apply the finite reduction calculation. In both cases it suffices to compute $V$ of the right side of \eqref{eq:semisimple}.

\emph{The coefficient ring.}
If $s=0$, the ring $R_p^\Gamma$ is a field, with $V=\mathbb N$. For $s>0$ put $P=\mathbb F_p[x_1,\ldots,x_s]$. By Lemma~\ref{lem:simple} we can use the opposite of $D_{\mathbb F_p}(P)$. For $q=p^k$ the finite level
\[
   L_k=\operatorname{End}_{P^q}(P)
        \simeq \operatorname{Mat}_{q^s}(P^q)
\]
uses the monomial basis with exponents less than $q$ in each coordinate. These levels increase with $k$ and their union is $D_{\mathbb F_p}(P)$. Indeed, repeated commutation $q$ times with multiplication by $x_i$ equals commutation with $x_i^q$ by the characteristic-$p$ binomial identity. Hence operators of order less than $q$ lie in $L_k$. Conversely, an element of $L_k$ is killed by the $q$-fold commutator with each $x_i$. The commutator maps commute, so a sequence of $s(q-1)+1$ commutations with variables kills it by repetition. Commutators with arbitrary polynomials expand into these by the product rule for a commutator with a product of multipliers, proving finite order.

By the Quillen--Suslin theorem \cite{Quillen,Suslin}, all finite projective modules over the polynomial ring $P^q$ are free. Passing to a matrix ring or its opposite identifies the monoid $V$ with $\mathbb N$ by taking the rank of the corresponding projective over $P^q$. Concretely one can use the first diagonal matrix unit and reconstruct the module from the resulting summand by the matrix units. Thus the unit of the ring has class $q^s$. The unital inclusion from level $k$ to level $k+1$ induces multiplication by $p^s$ on $\mathbb N$, since an additive map of this monoid is determined by the image of $1$ and must take $q^s$ to $(pq)^s$. The direct limit is $\mathbb Z[1/p]_{\ge0}$ by dividing the rank at level $k$ by $q^s$. The monoid calculation passes to the union because each idempotent matrix, and every pair of matrices exhibiting an isomorphism, already occurs at a finite level.

\emph{Variation over $X_p$.}
A finite matrix of locally constant functions is constant on a finite partition into residue classes. An idempotent matrix therefore gives a locally constant function to the computed monoid. Conversely finitely many classes on a partition have representatives of a common matrix size by adjoining zero blocks. Isomorphisms between the given projectives can be chosen on a common finite refinement and combined using the indicator idempotents. This proves the monoid formula. Group completion is computed on the same finite partitions. The last assertions follow since these monoids embed additively in their group completions.
\end{proof}

\begin{corollary}
If $r>0$, the reduced operator ring $D(A)/p^eD(A)$ has centre $\mathbb Z/p^e\mathbb Z$, and its completion in powers of $p$ taken from $D(A)$ has centre $\mathbb Z_p$. For $s=0$, the projectives corresponding to nonconstant indicator functions in Theorem~\ref{th:projective} thus exhibit nontrivial decompositions of the regular module even though there are no nontrivial central idempotents.
\end{corollary}
\begin{proof}
Any central element commutes with the multiplications, so is multiplication by its value at one, also after reduction by faithfulness. Commuting with the $\partial_{z_j}$ removes every positive divided power coefficient. If an element of $T/p^eT$ has a nonzero coefficient at $n\ne0$, select a coordinate $i$ with $n_i>0$. Commutation with $\binom{E_i}{n_i}$ evaluated at one forces this coefficient to vanish, a contradiction. Thus the centre consists of scalars. In the inverse limit the component maps are surjective and centrality is determined componentwise. A decomposition at the level of modules follows from adding complementary indicator functions in $V(R)$.
\end{proof}

\section{Derivations and their Hasse--Schmidt extensions}\label{sec:hs}

The first-order part admits an explicit description without interpolation. We use ordinary $\mathbb Z$-derivations and their extensions to higher order in the Hasse--Schmidt sense \cite{Narvaez}. No compatibility with an additional divided power operation is imposed. The distinction is pertinent given the theories of differentials and special derivations for divided power algebras in \cite{KKM,Ikonicoff}.

For a positive integer $m$ and distinguished variable $t_i$ put
\begin{equation}\label{eq:multiplier}
   B_i(m)=\prod_{\substack{p: \ h_{i,p}<p\\ h_{i,p}\mid m}}p.
\end{equation}
This product is finite by \eqref{eq:conditions}. In the multiple zeta case it is the squarefree product of the primes $p\ge5$ with $p-1\mid 2m$.

\begin{theorem}\label{th:der}
An integral derivation is determined by the values on $t_i$ and $z_j$. One may prescribe arbitrary images of the $z_j$ in $A$. The possible images $f_i$ of the $t_i$ are independently specified by
\begin{equation}\label{eq:tangent}
     f_i\in\bigoplus_{\substack{n\in\mathbb N^r\\ n_i\ge1}}
                 B_i(n_i)u_n\Gamma .
\end{equation}
Equivalently $f_i\in A\cap t_i B$ and for each prime $p$ with $h_{i,p}<p$ its image modulo $p$ is a multiple of $t_i$ in $A/pA$.
\end{theorem}
\begin{proof}
Extend an integral derivation $\delta$ to the rational polynomial ring, where its values on the variables determine it uniquely. By the matrix-entry theorem applied to $t_i$ we have $f_i\in A\cap t_i B$. If $h=h_{i,p}<p$, the element $t_i^h/p$ lies in $A$. Differentiating gives
\[
              h t_i^{h-1} f_i\in pA.
\]
The annihilator of $t_i^{h-1}$ in $A/pA$ is precisely $(t_i)$ by the free basis $1,t_i,\ldots,t_i^{h-1}$ over the other factors in Proposition~\ref{prop:fibre}. Since $h$ is a unit modulo $p$, the stated test follows.

For that same prime the coefficient of $t_i^b w^q/q!$ in the local basis differs from its coefficient on $u_n$ by a unit, with $w=t_i^h/p$, $n_i=qh+b$ and $0\le b<h$. Modulo $p$, membership in $(t_i)$ says exactly that all coefficients with $b=0$ vanish. Taking all such primes proves equivalence with \eqref{eq:tangent}, since the divisors to be imposed are pairwise coprime.

Conversely, work at any prime $p$ and use the local presentation in the proof of Proposition~\ref{prop:fibre} before reduction. Each $\delta(z_j)=g_j$ is unrestricted since
\[
      \delta(z_j^k/k!)=g_j z_j^{k-1}/(k-1)!\qquad(k\ge1).
\]
For $h_{i,p}=p$ the same argument applies to $t_i$. For $h_{i,p}<p$ we have just checked the condition ensuring $\delta(w)=h t_i^{h-1}f_i/p\in A\otimes\mathbb Z_{(p)}$. Ordinary differentiation of $w^k/k!$ and of $t_i^b$ therefore preserves the local algebra. Products involve only finitely many coordinates, and intersection of these local lattices in $B$ is $A$ by the integral basis. This proves sufficiency.
\end{proof}

The local condition is weaker than global divisibility by $t_i$ in $A$. This difference is visible in the quotient by the derivations of the form $A E_i$ in this direction.

\begin{corollary}\label{cor:log}
Write $M_i$ for the right side of \eqref{eq:tangent}. Then, as additive groups,
\[
 \frac{M_i}{t_i A}\simeq
 \bigoplus_{\substack{n\in\mathbb N^r\\ n_i\ge1}}
       u_n\left(\Gamma/K_i(n_i)\Gamma\right),
 \qquad
 K_i(m)=\prod_{p: \,h_{i,p}\mid m}p^{v_p(m)} .
\]
The isomorphism sends the class of $B_i(n_i)u_n g$ to the class of $u_n g$ in the indicated summand.
\end{corollary}
\begin{proof}
Multiplication by $t_i$ gives the coefficient $H_i(m)/H_i(m-1)$ at exponent $m$. At $h_{i,p}<p$ this ratio has valuation $1+v_p(m)$ if $h_{i,p}\mid m$ and zero otherwise. At $h_{i,p}=p$ it has valuation $v_p(m)$. Dividing by $B_i(m)$ gives precisely $K_i(m)$.
\end{proof}

For a length $s\ge1$ call a derivation $\delta$ integrable to length $s$ when there is a $\mathbb Z$-algebra map
\[
  \Phi:A\longrightarrow A[Y]/(Y^{s+1}),\qquad
  \Phi(a)\equiv a+\delta(a)Y\pmod{Y^2}.
\]
Equivalently its successive coefficient maps form a Hasse--Schmidt derivation through degree $s$. At infinite length replace the target by $A[[Y]]$. This requires the multiplicativity identities in the parameter $Y$. We impose no iteration law involving two parameters.

\begin{theorem}\label{th:hs}
Let $\varepsilon:A\to\mathbb Z$ be the augmentation and put $P_s=\prod_{p\le s}p$. An integral derivation $\delta$ is integrable to length $s$ precisely when
\begin{equation}\label{eq:hscondition}
      \varepsilon(\delta(z_j))\in P_s\mathbb Z
                      \qquad(j\in J).
\end{equation}
For infinite length the condition is $\varepsilon\delta=0$. Whenever the condition holds, the linear substitution
\[
 t_i\longmapsto t_i+Y\delta(t_i),\qquad
 z_j\longmapsto z_j+Y\delta(z_j)
\]
on the rational polynomial ring restricts to a map of the required length. At infinite length it even takes values in $A[Y]$.
\end{theorem}
\begin{proof}
If $\Phi$ exists and $p\le s$ is prime, apply it to $p!\,z_j^{[p]}=z_j^p$ and then augment the coefficients, where $z_j^{[p]}=z_j^p/p!$. The coefficient of $Y^p$ on the right is precisely $\varepsilon(\delta(z_j))^p$, since the constant term of the augmented image of $z_j$ vanishes. On the left it is divisible by $p!$. Thus $p\mid\varepsilon(\delta(z_j))$. For infinite length all these integers vanish, and $\varepsilon(\delta(t_i))=0$ already by \eqref{eq:tangent}. The rational polynomial description now gives $\varepsilon\delta=0$ on all of $A$.

For sufficiency, first note that any polynomial in $Y$ with coefficients in $A_+$ has all its divided powers in $A[Y]$. Apply Lemma~\ref{lem:dp} to the individual coefficients and the multinomial formula. The same assertion holds over $\mathbb Z_{(p)}$ by clearing a denominator prime to $p$. Write $g_j=\delta(z_j)$ as an integer $c$ plus an element of $A_+$. The substituted $z_j$ is $z_j+Y(g_j-c)+cY$. The first two terms together have all divided powers in $A[Y]$. For the last, $c^k/k!$ is integral when $k\le s$, because each prime $\le k$ divides $c$ and $v_p(k!)\le k$. When $s$ is infinite, $c=0$. The binomial formula therefore handles every divided power of the substituted $z_j$ after truncation to the specified length.

For a distinguished variable it suffices to work locally. Write $f_i=\delta(t_i)$, which has zero augmentation. At a prime with $h_{i,p}=p$ the result follows from the divided powers of $t_i+Y f_i$. Otherwise let $h=h_{i,p}$. Modulo $p$ the polynomial $t_i+Y f_i$ is a multiple of $t_i$ by Theorem~\ref{th:der}. Its $h$th power vanishes there, so
\[
             (t_i+Y f_i)^h/p
\]
has coefficients in the localized lattice, all of augmentation zero. Its divided powers are therefore integral locally. These are the required images of the divided powers of $w=t_i^h/p$. Intersecting the local lattices coefficientwise proves the asserted restriction. The first-order coefficient equals the original $\delta$ by uniqueness in the rationalization.
\end{proof}

\begin{corollary}
The quotient of the abelian group of derivations by those integrable to length $s$ is
\[
           \prod_{j\in J}\mathbb Z/P_s\mathbb Z.
\]
At infinite length the quotient is $\prod_{j\in J}\mathbb Z$. In particular if $J$ is nonempty, the filtration by finite lengths drops exactly at the prime lengths.
\end{corollary}
\begin{proof}
The coordinate homomorphism $\delta\mapsto(\varepsilon(\delta(z_j)))_j$ is onto the full product by Theorem~\ref{th:der}, since each polynomial uses only finitely many variables. Take the indicated kernels. If $s=p$ is prime, the derivation $P_{p-1}\partial_{z_j}$ detects the strict drop.
\end{proof}

Infinite integrability and generation by derivations are different issues here. If $r\ge1$ and $J$ is empty, every derivation integrates to infinite length by Theorem~\ref{th:hs}. Yet the operators generated by all derivations and all multiplications do not exhaust $D(A)$. Indeed the diagonal block argument of Theorem~\ref{th:ring} applies to the entire family of operators of order one, because it has a common order bound.

\section{Images of the distinguished variable}\label{sec:subimages}

Return to the single distinguished variable with denominators \eqref{eq:actual}. We ask what happens to $t$ when invertibility is dropped. Write $A_+$ for the augmentation ideal and $J_t=A\cap tB$, with $B=\mathbb Q[t,z_j:j\in J]$. The ordinary variables in $B$ have total degree one for purposes of Taylor expansion here, regardless of their weights in applications. We use unital ring endomorphisms throughout. Every such map preserves the augmentation by its uniqueness. Write $\lambda(\sigma)$ for the coefficient of $t$ in the linear part of $\sigma(t)$ over $\mathbb Q$.

\begin{theorem}\label{thm:subimages}
A choice of $f,g_j\in A_+$ defines an endomorphism by $t\mapsto f$, $z_j\mapsto g_j$ precisely when
\begin{equation}\label{eq:fpcriterion}
 f^{(p-1)/2}\in pA\qquad\text{for every prime }p\ge5 .
\end{equation}
For every such map $\sigma$, the ordinary linear part of $f$ is $\lambda(\sigma)t$. If $\lambda(\sigma)\ne0$, then $f\in J_t$. More precisely, at every $p\ge5$ not dividing $\lambda(\sigma)$ we have $f\in tA_{(p)}+p(J_t)_{(p)}$.
\end{theorem}

\begin{proof}
A rational polynomial substitution is determined by the images of its variables, and any integral map extends uniquely to the rationalization. For the divided power part one may freely prescribe the $g_j$ by divided power closure, in accord with the polynomial universal property \cite{PDpoly}. At $2,3$ the same argument works for $t$. At $p\ge5$, put $h=(p-1)/2$. With $R=\mathbb Z_{(p)}$ the required presentation is
\[
 A_{(p)}=\Gamma_R(w,z_j:j\in J)[t]/(t^h-pw),\qquad w=t^h/p .
\]
Indeed $t^b w^k/k!$ for $0\le b<h$ differs from $u_{kh+b}$ by a unit, by \eqref{eq:actual}. Thus the remaining requirement is that $f^h/p$ belong to $A_{(p)}$, since it then has zero constant term and admits every divided power there. Closure under divided powers persists on localization by homogeneity of each power. Intersecting all local lattices proves \eqref{eq:fpcriterion}.

We give the local argument even at primes occurring in denominators of the polynomial expression for $f$. Modulo $p$ write the displayed ring as $C_p[t]/(t^h)$. Here
\begin{equation}\label{eq:digitsforendo}
 C_p=\mathbb F_p[W_a,Z_{j,a}:a\ge0,j\in J]/(W_a^p,Z_{j,a}^p),
\end{equation}
where the variables are the reductions of the divided powers of $w,z_j$ of index $p^a$. This follows by expanding the exponent in base $p$ and using Legendre's formula. Let $\mathfrak n$ be the ideal of the variables in $C_p$. Every element of $\mathfrak n$ is nilpotent, including with infinitely many variables, since every element has finite support.

Write $\bar f=b+t u$ with $b\in\mathfrak n$. If $p\nmid\lambda(\sigma)$, the constant coefficient $u_0$ of $u$ in $t$ is a unit of $C_p$. The coefficient of $t^{h-1}$ in $\bar f^h$ is
\[
 b\bigl(h u_0^{h-1}+b v\bigr)
\]
for some $v\in C_p$. The parenthesis is a unit, so $b=0$. This gives divisibility by $t$ modulo $p$. To interpret the conclusion integrally we first exclude rational terms of Tate exponent zero.

For all sufficiently large primes the coefficients of the fixed polynomial $f$ have denominators prime to $p$, all its ordinary variable exponents are below $p$, and its $t$-exponents are below $h$. In these coordinates $b$ is the reduction of $f(0,z)$. If $\lambda(\sigma)\ne0$, its vanishing for all sufficiently large primes implies $f(0,z)=0$. Even when $\lambda(\sigma)=0$, condition \eqref{eq:fpcriterion} implies $b^h=0$. If the lowest nonzero homogeneous part of $f(0,z)$ had degree one or two, its $h$th power would be a nonzero polynomial of degree at most $p-1$ for all large $p$. No term of this degree is lost modulo the $p$th powers. Thus $f(0,z)$ has no terms of degree below three, in particular no linear terms.

Finally, for $\lambda(\sigma)\ne0$ and $p\nmid\lambda(\sigma)$ as above, the expansion in the local basis $1,t,\ldots,t^{h-1}$ can still contain a constant coefficient $b'$ over $\Gamma_R(w,z)$. We have proved that $b'$ is divisible by $p$ and contains only positive divided powers of $w$. For $p\mid k$ the term $p w^k/k!$ need not be divisible by $t$, as the example below illustrates. The precise conclusion of this argument is
\[
 f\in tA_{(p)}+p(J_t)_{(p)} .
\]
\end{proof}

\begin{example}
Fix $p\ge5$ and $h=(p-1)/2$. Choose an integer $M$ prime to $p$ clearing all polynomial denominators of $p u_{ph}/t$ away from $p$. Then
\[
 f=t+p M u_{ph}
\]
is an image of $t$ with $\lambda=1$. Indeed it reduces to $t$ at $p$ and is a multiple of $t$ in the local ring at every other prime. However $v_p(H_{ph}/H_{ph-1})=2$, so $f/t$ is not integral locally at $p$.
\end{example}

The action on the rational cotangent space preserves the line of $t$, so $\lambda$ is a multiplicative character of the endomorphism monoid. Every integral linear substitution preserving this line comes from an endomorphism, by \eqref{eq:fpcriterion}. In particular, if $J$ is nonempty then this line is the only nonzero proper common invariant rational subspace. A vector with a nonzero $z_j$ coefficient can be sent to any coordinate direction by setting the other images to zero.

\subsection{Two ideals generated by images}
Let $U$ be the ideal generated by $\sigma(t)$ for $\lambda(\sigma)=1$ and let $V$ be the corresponding ideal for $\lambda(\sigma)\ne0$. Both are contained in $J_t$. For $p\ge5$ write $\rho_p:A\to C_p$ for reduction modulo $(p,t)$, and put $\mathfrak w=(W_a:a\ge0)$ in \eqref{eq:digitsforendo}. In the next formulas $\mathfrak w$ and $\mathfrak n$ always refer to the indicated prime.

\begin{theorem}\label{thm:twoideals}
The two ideals are given by
\begin{align*}
 U&=\{f\in J_t:\rho_p(f)=0\text{ for every }p\ge5\},\\
 V&=\{f\in J_t:\rho_p(f)\in\mathfrak w^3+\mathfrak w\mathfrak n^3
                 \text{ for every }p\ge5\}.
\end{align*}
The respective quotients of $J_t$ are
\[
 J_t/U\simeq\bigoplus_{p\ge5}\mathfrak w,\qquad
 J_t/V\simeq\bigoplus_{p\ge5}\mathfrak w/(\mathfrak w^3+\mathfrak w\mathfrak n^3)
\]
as $A$-modules via the reductions. In particular
$(t)\subsetneq U\subsetneq V\subsetneq J_t$.
\end{theorem}
\begin{proof}
Every element of $J_t$ maps to $\mathfrak w$ and has zero image for all sufficiently large $p$, by its finite polynomial expression. The kernel description of $U$ follows from Theorem~\ref{thm:subimages} in one direction. Conversely let $f$ satisfy the indicated conditions, with linear term $a t$. Then $t+f-at$ satisfies \eqref{eq:fpcriterion} and has linear coefficient one. Since $t\in U$, this gives $f\in U$.

The map $J_t\to\bigoplus_{p\ge5}\mathfrak w$ is onto. At one prime, the local description gives every indicated monomial using a positive divided power of $w$. Lift to $J_t$ by clearing denominators prime to $p$ and adjusting by an integer inverse modulo $p$. Now kill the finitely many other nonzero residues by multiplication by an integer congruent to one at $p$ and zero at those primes. This proves the first quotient formula.

We need a calculation in $C_p$. The ideal generated by all $b\in\mathfrak w$ satisfying $b^h=0$, $h=(p-1)/2$, is
\begin{equation}\label{eq:wprime}
 \mathfrak w^3+\mathfrak w\mathfrak n^3 .
\end{equation}
First a nonzero $b$ has lowest total degree at least three by the same degree argument as above. If its cubic part is nonzero, take the least $W$-degree $a$ in that part. If $a=1$ or $2$, the term of total degree $3h$ and $W$-degree $ah$ in $b^h$ is the $h$th power of a nonzero polynomial of bidegree $(a,3-a)$. Both new degrees are at most $p-1$. This polynomial survives truncation, which is impossible. Hence its cubic part belongs to $\mathfrak w^3$. For the converse, cubes of linear forms in the $W$'s and products of one $W$ with the cube of any linear form have zero $h$th power because $3h\ge p$. Polarization expresses products of three linear forms as linear combinations of cubes since $6$ is invertible. This proves \eqref{eq:wprime}.

Every generator of $V$ has image with zero $h$th power. Conversely, lift any such $b\in\mathfrak w$ to $x\in J_t$ using only monomials in the divided powers of $w,z_j$ in the local chart, with no residual $t$-powers. Each monomial has positive $w$-degree. Clearing denominators away from $p$ and correcting by an integer inverse modulo $p$ preserves the prescribed reduction. In particular $x$ has zero linear term. Choose $M\equiv1\bmod p$ clearing the ordinary polynomial denominators of $x/t$ at all other primes. For
\[
 f=p t+M x
\]
we have $\lambda=p$, and $f$ is a multiple of $t$ locally away from $p$. At $p$ its reduction in $C_p[t]/(t^h)$ is exactly $b$, as needed. Thus each such $b$ supported at one prime comes from an image with nonzero linear coefficient. Using $U\subset V$ and the surjection already proved gives the second description and quotient.

Finally $5u_2=t^2/2$ belongs to $U$ but not to $(t)$, since $H_2=10$ and $t/2$ is not integral. The classes $W_0^3$ and $W_0$ at $p=5$ witness the other two strict inclusions by the quotient descriptions. 
\end{proof}

\subsection{Polynomial families starting at the identity}

The smaller ideal has an interpretation in terms of both infinitesimal and finite changes. A polynomial family from the identity to $\sigma$ means a unital map $A\to A[Y]$ evaluating at $0,1$ to the given endpoints. Requiring one such family is important, as a chain of two families would allow every endomorphism.

\begin{theorem}\label{th:paths}
For an endomorphism $\sigma$ of the ring with \eqref{eq:actual} the following are equivalent.
\begin{enumerate}
\item There is a polynomial family from the identity to $\sigma$.
\item $\sigma(t)\in U$.
\item There is an integral derivation $\delta$ with $\delta(t)=\sigma(t)-t$ and $\delta(z_j)=\sigma(z_j)-z_j$ for every $j$.
\end{enumerate}
Whenever they hold one can interpolate the images of all the variables linearly. These endomorphisms form a submonoid and are precisely the endomorphisms preserving $U$ by inclusion.
\end{theorem}
\begin{proof}
Write $F(Y)$ for the image of $t$ in such a family. Evaluation at any integer preserves the augmentation, so $F$ has zero augmentation coefficientwise. For each $p\ge5$ one has $F^h\in pA[Y]$, since $t^h/p\in A$. Reduce and write $F=b(Y)+t u(Y)$ in the local presentation, where $b\in C_p[Y]$ and $b(0)=0$. If $b\ne0$, take its least nonzero coefficient, in degree $i$. Since $F(0)=t$, the coefficient of $Y^i t^{h-1}$ in $F^h$ is $h$ times that coefficient of $b$. Terms using two copies of $b$ have larger $Y$-degree. This is impossible. Thus $\rho_p(F)=0$ coefficientwise at every such prime. Taking sufficiently large primes as in Theorem~\ref{thm:subimages} also gives $F\in J_t[Y]$. Theorem~\ref{thm:twoideals} now gives $F\in U[Y]$.

By Theorem~\ref{th:der} the set of values $\delta(t)$ is exactly $U$. Since $t\in U$ and the other values are unrestricted, this proves equivalence of the second and third assertions. All prescribed values in the third assertion have zero augmentation. The polynomial construction of Theorem~\ref{th:hs} therefore applies. Its endpoint equals $\sigma$ by uniqueness after rationalization.

Composition of two families with the same parameter, extending by $Y\mapsto Y$, proves closure under composition. Each generator of $U$ in its original definition is the image of $t$ under a member of this submonoid, by the second assertion. Closure therefore implies preservation of $U$. The converse follows from $t\in U$.
\end{proof}

For comparison, multiplying all variable images of an arbitrary endomorphism by $Y$ gives a family from the augmentation to that endomorphism. Indeed the rational coordinate algebra is graded by ordinary total degree and its integral basis is homogeneous for this grading. Two families therefore suffice. To see why one can fail even for maps with nonzero linear part, use the construction of Theorem~\ref{thm:twoideals} at five with $b=W_0^3$. The resulting endomorphism sends $t$ outside $U$, although its linear coefficient is five.

\section{Substitutions and thresholds of singularities}\label{sec:threshold}

When $\lambda=0$ there are genuinely different substitutions. For instance, if $1\in J$, the substitution $t\mapsto z_1^3$ is allowed by $3(p-1)/2\ge p$ at $p\ge5$ and divided power closure. In this section all polynomials use only finitely many of the variables. We call $f\in B$ with zero constant term \emph{admissible up to scaling} if $\sigma(t)=c f$ for an endomorphism of $A$ and a nonzero integer $c$.

\begin{lemma}\label{lem:scale}
A polynomial $f(t,z_1,\ldots,z_d)$ is admissible up to scaling if and only if for all sufficiently large primes $p$ its ordinary coefficient reduction satisfies
\begin{equation}\label{eq:scaletest}
 f^{h}\in (t^h,z_1^p,\ldots,z_d^p)\quad\text{over }\mathbb F_p,\qquad h=(p-1)/2 .
\end{equation}
\end{lemma}
\begin{proof}
Clear the rational denominators of $f$ by an integer. At primes not dividing that integer the ordinary variables in $A/pA$ generate precisely the truncated polynomial algebra in \eqref{eq:scaletest}, by \eqref{eq:digitsforendo}. Multiplication by any fixed nonzero integer changes only finitely many tests. Conversely one can multiply the cleared polynomial by the product of the finitely many remaining exceptional primes to ensure \eqref{eq:fpcriterion} everywhere.
\end{proof}

\subsection{A support criterion}
The following test compares the exponent of $t$ with one and all other exponents with two. The strict inequality in the first coordinate is essential. The proof uses the same principle of counting possible multinomial contributions that occurs in calculations of $F$-thresholds for diagonal and binomial hypersurfaces \cite{HerDiag,HerBin}.

\begin{proposition}\label{prop:convex}
Let $P$ be the convex hull of the exponent vectors of the nonzero monomials of $f$ over $\mathbb Q$. If $P$ is disjoint from
\[
 [0,1)\times[0,2]^d ,
\]
then $f$ is admissible up to scaling. If the exponent vectors are affinely independent, this is also necessary.
\end{proposition}
\begin{proof}
A surviving monomial in \eqref{eq:scaletest} would provide a point of the intersection by dividing its exponents by $h$. Conversely, a nonempty intersection gives a rational convex combination there, since the system of rational linear inequalities can be made closed by slightly reducing the first upper bound to a rational number still above the given first coordinate. Let $D$ clear the denominators of its coefficients. For infinitely many primes $p\equiv1\bmod 2D$ the numbers of copies of the monomials prescribed by $h$ times these coefficients are integers. Such primes can for example be obtained from prime divisors of cyclotomic values $\Phi_{2D}(N)$, taking $N$ divisible by $2D$ and by any finite list of excluded primes. Indeed the value is coprime to $N$, has absolute value greater than one for large $N$, and a root of $\Phi_{2D}$ modulo a prime not dividing $2D$ has order $2D$ by separability. The multinomial coefficient is nonzero modulo $p$ since $h<p$. Excluding the finitely many primes of bad coefficients, affine independence prevents a second contribution to the same monomial. Its exponents survive the test.
\end{proof}

For nonzero rational coefficients and positive exponents this gives
\begin{align*}
 t^a+\sum_{j=1}^d c_j z_j^{b_j}
 &\ \text{admissible up to scaling}
 &&\Longleftrightarrow\quad 1/a+\sum_j 2/b_j\le1,\\
 \sum_{j=1}^d c_j z_j^{b_j}
 &\ \text{admissible up to scaling}
 &&\Longleftrightarrow\quad \sum_j 2/b_j<1 .
\end{align*}
Indeed the respective upper bounds on the convex coefficients are $1/a$ (strict) and $2/b_j$ (weak). For example $t^2+z_1^4$ passes the test whereas $z_1^4+z_2^4$ fails. Without affine independence cancellation matters. The polynomial $(z_1+z_2)^3$ passes, although its hull contains the midpoint $(0,3/2,3/2)$.

\subsection{Comparison at the origin}
For a nonzero rational polynomial $g$ vanishing at the origin let $\ell(g)$ be its log canonical threshold there. Equivalently it is the supremum of the real $c$ for which $|g|^{-2c}$ is locally integrable near the complex origin. We recall the comparison in the form needed here. For a prime of good coefficient reduction put $\mathfrak m=(X_1,\ldots,X_e)$ in the polynomial ring over $\mathbb F_p$ in the variables of $g$ and
\[
 \nu_g(q)=\max\{a\ge0:g^a\notin (X_1^q,\ldots,X_e^q)\},
 \qquad c_p(g)=\lim_{j\to\infty}\nu_g(p^j)/p^j .
\]
The invariant $c_p(g)$ is the $F$-pure threshold at the origin. Localization at $\mathfrak m$ does not affect the displayed test since the quotient is local Artinian. We use the comparison of test ideals and multiplier ideals \cite{HY} in the threshold formulation of Musta\c{t}\u{a}, Takagi and Watanabe \cite[Proposition 1.9 and Theorems 3.3--3.4]{MTW}. For all sufficiently large $p$,
\begin{equation}\label{eq:MTW}
 c_p(g)\le\ell(g),\qquad
 \lim_{p\to\infty}c_p(g)=\ell(g),\qquad
 \nu_g(p)=\lceil p c_p(g)\rceil-1 .
\end{equation}
We will also use
\begin{equation}\label{eq:finitejump}
 g^a\notin\mathfrak m^{[p]}\ \Longrightarrow\
 c_p(g)\ge a/(p-1),\qquad
 \mathfrak m^{[q]}=(X_1^q,\ldots,X_e^q).
\end{equation}
Indeed, in the expansion $g^a=\sum_{0\le i_j<p} X^i G_i(X)^p$, some $G_i$ has nonzero constant term. If $g^b\notin\mathfrak m^{[q]}$, the corresponding $G_i g^b$ survives modulo $\mathfrak m^{[q]}$. The residue classes of exponents in the expansion are disjoint, so $g^{a+pb}\notin\mathfrak m^{[pq]}$. Iteration gives \eqref{eq:finitejump}.

\begin{theorem}\label{thm:singular}
For a nonzero $f$ with zero constant term put $g(s,z)=f(s^2,z)$.
\begin{enumerate}
\item If $\ell(g)<1/2$ then $f$ is admissible up to scaling. If $\ell(g)>1/2$ then it is not.
\item If $f$ is independent of $t$ and $\ell(f)=1/2$, it is admissible up to scaling exactly when $c_p(f)=\ell(f)$ for only finitely many primes.
\end{enumerate}
\end{theorem}
\begin{proof}
In the quotient by $\mathfrak m^{[p]}$ in the $s,z$ variables, condition \eqref{eq:scaletest} says $s g^h=0$. This equivalence uses $2h=p-1$ and the distinct powers of $s^2$. If $\ell(g)<1/2$, \eqref{eq:MTW} and \eqref{eq:finitejump} give $g^h=0$ in this quotient for all large $p$.

Conversely $s g^h=0$ implies that $g^h$ belongs to the ideal generated by $s^{p-1}$ in the quotient. There $g^{h+1}$ belongs to the same ideal and has zero derivative in $s$, because $\partial_s g$ is divisible by $s$. The derivative descends to the quotient and is injective on that ideal, by the monomial basis. Thus $\nu_g(p)\le h$ and $c_p(g)\le(h+1)/p$ by \eqref{eq:MTW}. If \eqref{eq:scaletest} holds at all large primes, passage to the limit gives $\ell(g)\le1/2$.

In the absence of $t$ the test is simply $f^h=0$ modulo $\mathfrak m^{[p]}$. Its failure implies $c_p(f)\ge1/2$ by \eqref{eq:finitejump}, and conversely this inequality implies failure by \eqref{eq:MTW}. This proves the boundary statement.
\end{proof}

The boundary conclusion has a useful unconditional special case. Suppose $f$ is independent of $t$, both its global and origin log canonical thresholds are $1/2$, and its global Bernstein--Sato polynomial has no root $-1/2-n$ for $n$ a positive integer. By Musta\c{t}\u{a}'s equality criterion \cite[Corollary 1.4]{MustBS}, the global $F$-pure threshold equals $1/2$ for every sufficiently large odd prime. The threshold at the origin is at least this large, and the comparison at the origin gives the reverse inequality. No nonzero multiple then occurs as an image of $t$.

\subsection{Encoding other thresholds by adding variables}
The equality problem of \cite[Conjecture 3.6, Problems 3.7--3.8]{MTW} asks about primes at which the limiting value is attained. We give a reformulation for primes in specified arithmetic progressions. We do not assume or prove that such equality primes are infinite.

\begin{theorem}\label{thm:encode}
Let $f(z)$ be a nonzero rational polynomial vanishing at the origin with $\ell(f)=a/b$, where $0<a\le b$ are integers. Let $M$ be any positive multiple of $4b$. Assume there are enough variables in $J$ to take $r=M(2b-a)/(4b)$ fresh divided power variables. Put
\[
 G=f(z)^4+y_1^M+\cdots+y_r^M .
\]
For all sufficiently large primes $p$ the following statements are equivalent.
\begin{enumerate}
\item The local assignment $t\mapsto G$ does not extend to a substitution on $A_{(p)}$ with the other variables fixed.
\item $p\equiv1\bmod M$ and $c_p(f)=\ell(f)$.
\end{enumerate}
Consequently no nonzero integer multiple of $G$ can be an image of $t$ over $\mathbb Z$ if and only if there are infinitely many equality primes congruent to one modulo $M$.
\end{theorem}
\begin{proof}
For large primes all ordinary polynomial coefficients are integral locally. The local assignment fails precisely when $G^h$ survives in the ordinary variables truncated at $p$. The terms with given counts $k_i$ of the $y_i^M$ have disjoint $y$-exponents for distinct count vectors, and the multinomial coefficients are units. Survival is therefore equivalent to the existence of integers
\[
 0\le k_i\le \lfloor(p-1)/M\rfloor,\qquad
 j=h-\sum_i k_i\ge0,\qquad 4j\le\nu_f(p).
\]
They satisfy
\[
 (p-1)\frac ab
 =4\left(h-r\frac{p-1}{M}\right)
 \le4j\le\nu_f(p)\le(p-1)c_p(f)\le(p-1)\frac ab .
\]
The last two inequalities are \eqref{eq:finitejump} and \eqref{eq:MTW}. Thus every $k_i=(p-1)/M$, forcing the congruence since $r>0$. Equality of thresholds follows too. Conversely, under the second condition, take these $k_i$. Then $4j=(p-1)a/b$ and $\nu_f(p)=\lceil pa/b\rceil-1=(p-1)a/b$. The corresponding term survives. Lemma~\ref{lem:scale} gives the global equivalence.
\end{proof}

One can retain finite exceptional primes when recording the integer multipliers. For any $f\in B$ of constant term zero, the set of $c\in\mathbb Z$ for which $cf$ occurs as an image is an ideal of $\mathbb Z$. Indeed, for each prime first require $cf\in A_{(p)}$. For $f\ne0$ this requires $v_p(c)\ge b_p$, where $b_p\ge0$ is obtained by clearing the $p$-part of the denominators in the integral basis. At $p\ge5$ increase $b_p$ by one precisely if $(p^{b_p} f)^h$ is nonzero modulo $pA_{(p)}$. This is both necessary and sufficient, since an additional factor of $p$ always works locally and multiplication by a unit does not affect the test. If infinitely many exponents are positive the ideal is zero. Otherwise the product of the indicated prime powers generates it. In Theorem~\ref{thm:encode} the large-prime factors are thus squarefree and supported exactly on the indicated equality primes.

\section{Conditional application to numerical multiple zeta values}

Let $L$ denote the $\mathbb Z$-span of $1$ and the convergent sums
\[
  \zeta(k_1,\ldots,k_d)=
  \sum_{0<n_1<\cdots<n_d}
       n_1^{-k_1}\cdots n_d^{-k_d}
       \qquad(k_i\ge1,\ k_d\ge2).
\]
The application has the following explicit hypothesis. Assume there exist real numbers $z_j\in L$ such that, with $t=\zeta(2)$ and \eqref{eq:actual}, the elements
\[
  \frac{t^n}{H_n}\prod_j\frac{z_j^{\alpha_j}}{\alpha_j!}
\]
form a $\mathbb Z$-basis of $L$, with no restriction on the nonnegative finite-support indices. This includes both membership and independence. Under this hypothesis evaluation gives a ring isomorphism from $A$ to $L$ by the specified basis and ordinary multiplication. A rational polynomial relation among these generators would contradict independence upon clearing denominators. The hypothesis is stronger than a dimension formula over $\mathbb Q$. We make no claim here to establish it for numbers.

\begin{corollary}
Under the stated hypothesis, every abstract ring automorphism of $L$ sends $\zeta(2)$ to $\pm\zeta(2)$. Each sign occurs. Every finite-order integral differential operator preserves
\[
  L\cap \zeta(2)^b (L\otimes\mathbb Q)\qquad (b\ge0).
\]
The first of these ideals with $b>0$, modulo the differential submodule generated by $\zeta(2)$, has the prime decomposition and the stable submodules of Theorem~\ref{th:digits}. Every finite-characteristic quotient $L/NL$ with $N\ge2$ is Noetherian for the action induced by integral differential operators, whereas $L$ itself fails this property.
\end{corollary}
\begin{proof}
Transport Theorems~\ref{th:entries}, \ref{th:digits}, \ref{th:recover} and Corollary~\ref{cor:quot} along evaluation. The sign change on $t$ preserves the given lattice. For the ascending chain condition in each quotient, the union of any ascending chain of stable ideals is cyclic by Corollary~\ref{cor:quot}, so its generator already lies in one term.
\end{proof}

\subsection{A basis-free index on the numerical Tate line}

The numerical hypothesis names choices $z_j$ whose construction plays no role in the following consequence. Write $\tau=\zeta(2)$ and $T_L=L\cap\mathbb Q[\tau]$ inside the field of fractions. Let $T_L^{\le N,+}$ be its elements of polynomial degree at most $N$ in $\tau$ with constant term zero. Every part of this definition is invariant under changing $\tau$ to $-\tau$. Theorem~\ref{th:recover} therefore makes the resulting filtration intrinsic to $L$.

\begin{corollary}
Under the stated hypothesis the finite abelian group
\[
    G_N=\frac{T_L^{\le N,+}}
                 {D(L)\tau\cap T_L^{\le N,+}}
\]
has elementary abelian $p$-primary subgroup of dimension $A_p(N)$ at each $p\ge5$ and has trivial $2$- and $3$-primary subgroups. It satisfies
\[
     \lim_{N\to\infty} |G_N|^{1/N}=\exp(3).
\]
Every derivation of $L$ sends $\tau$ into the subgroup generated additively by
\[
   \left(\prod_{\substack{p\ge5\\ p-1\,\mid\,2m}}p\right)
           \frac{\tau^m}{H_m}\,z^{[\alpha]}
           \qquad(m\ge1).
\]
Each element of this subgroup occurs as the value at $\tau$ of a derivation integrable to infinite length.
\end{corollary}
\begin{proof}
The assumed independence identifies $T_L$ with the entire distinguished ring $T$ inside $A$, since a nonconstant term in any ordinary divided power variable cannot cancel against a rational polynomial in $\tau$. Thus $G_N$ is exactly the diagonal quotient used for $\Delta(N)$ in Theorem~\ref{th:index}. Its primary components follow from Theorem~\ref{th:digits}, and its order gives the limit by taking logarithms. Formula \eqref{eq:tangent} specializes to the asserted subgroup. In choosing the derivation set all $\delta(z_j)=0$. Theorem~\ref{th:hs} gives infinite integrability.
\end{proof}

For instance $H_2=10$. In $G_2$ the class of $\tau^2/10$ has order $5$, since $C(1,2)=5$. This measures an obstruction to obtaining an element from $\tau$ by an integral differential operator. Its membership in $L$ is already included in the hypothesis. Likewise, among possible values of a derivation at $\tau$, the multiples of $\tau^2/10$ on that single rational line are precisely the integer multiples of $\tau^2/2$. The same prime is visible to first-order and unrestricted operators at this exponent, while the two descriptions distinguish larger exponents. At $m=10$ the first-order coefficient must be divisible by $5$ because $2\mid10$, and the unrestricted coefficient must also be divisible by $5$ because $10=(20)_5$. At $m=6$ the first-order divisibility by $5$ persists but the unrestricted divisibility disappears, since $6=(11)_5$.

\end{document}